\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[width=6.23in,height=9.16in,footskip=28pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,67,103}
\definecolor{pine}{RGB}{32,111,101}
\definecolor{ochre}{RGB}{162,75,34}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\tikzset{diagram/.style={font=\footnotesize,text=ink,draw=ink,
  line join=round,line cap=round},
  guide/.style={draw=ink!17,thin},
  axis/.style={draw=ink!75,line width=.55pt}}

\usepackage[colorlinks,allcolors=ink,bookmarksnumbered=true,
 pdftitle={Tree-slot covers and biased links for complete hypergraphs},
 pdfauthor={Matthew Teschke}]{hyperref}
\newtheorem*{A}{Theorem A}
\newtheorem*{Aprime}{Theorem A$'$}
\newtheorem*{B}{Theorem B}
\newtheorem*{Bprime}{Theorem B$'$}
\newtheorem*{C}{Theorem C}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Planes}{\mathcal P}
\newcommand{\Ph}{\Phi}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\term}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\witness}[1]{\texttt{#1}}
\title{\vspace{-2.2em}\bfseries Tree-slot covers and biased links\\for complete hypergraphs}
\author{Matthew Teschke\qquad{\normalsize December 2026}}
\date{\vspace{-2.4em}}
\begin{document}
\maketitle
\begin{abstract}
Suppose every five-set contains a covered quartet. How sparse can
one color be in a two-coloring of triples if every uncovered quartet
must see both colors? For Giraud covers of minimum
limiting density at a fixed split $0<p\le1/2$, the sharp lower bound
on the density of either color is $p^3+\frac32p(1-p)^2$. We describe
all asymptotic minimizers up to $o(n^3)$ triple edits, even with
$o(n^4)$ exceptional quartets. For arbitrary covers we prove a link
inequality. Conditional on two theorems of Wang, we obtain the sharp
endpoint and simultaneous stability at $(5/16,5/16)$. Away from
balance we give a cover that improves both coordinates of a point
on the Giraud curve.

We also construct sparse covers by sharing slots for the branch
points of binary trees. This idea, combined with strip peeling in
uniformity five, gives
$c_4<15.294625115$, $c_5<164.24$ and $c_6<1062.48$ for the covering
constants $c_r=\inf_{k\ge r}(k-1)^{r-1}(1-\pi(K_k^{(r)}))$.
We determine the optimum in a weighted affine model for $r=4$.
For every $k\ge47$ the covering density scaled by
$(k-1)^3/4!$ satisfies $t_*(k,4)<2/3$.
\end{abstract}

\section{Main results}
How few $r$-sets must we choose so that every $k$-set contains one?
Taking complements turns this into Turán's problem for the complete
$r$-graph. The limiting minimum density of such a cover is
$t(k,r)=1-\pi(K_k^{(r)})$. A difficulty in improving
Sidorenko's 1995 and 2021 bounds for $r\ge4$ \cite{S95,S21} is
already visible when we enlarge a small cover. Replacing its vertices
by classes limits how many classes an independent set can meet, but
leaves it free to take many vertices in each. We make repetitions in
one class restrict the choices elsewhere in two ways. Several classes
can share a limit on how often they branch. We can also color triples and link
them to outside sets, sending the more frequent color to the smaller
set.

\subsection{Sharing branch points and biasing triple colors}
A cover has independence number at most $k-1$. We call such an upper
bound on independence a \emph{capacity}. To compare constructions at
different capacities we put $c_r=\inf_{h\ge r-1} h^{r-1}t(h+1,r)$.

\begin{A}[Tree slots and strip peeling]
Put $W=1+\sqrt{151/7}$ and $t_0=4/W$.
For $\Ph(t)=(4+t)^3(9/112+3/(64t))$ we have
\[
 c_4\le\Ph(t_0)<15.294625115,\qquad
 c_5<164.24,\qquad c_6<1062.48.
\]
\end{A}
The finite witnesses give $c_5<164.239615$ and $c_6<1062.475139$.
The limiting strip construction gives $c_5<164.239612$.
The $c_4$ bound saves $9.78\%$ over $4238804/250047$ \cite{S21}.
For $c_5,c_6$ the savings over Sidorenko's 1995 bounds $3125/16$
and $4131/2$ \cite{S95} are $15.91\%$ and $48.56\%$, respectively,
to two decimal places.

Split each class recursively into two parts. Each occupied leaf
after the first accounts for one branch point. By assigning
incomparable nodes to a common \emph{slot}, we can limit simultaneous
branching across trees. Theorem~A$'$ in Section~\ref{sec:optimal}
gives the weighted affine binary optimum with a fixed capacity charge
and a vanishing leaf condition. Proposition~\ref{p:alpha} uses the
actual independence number under a bound on normalized root masses.

For the second idea, assign an outside set to each color. Let each
triple form an edge with every vertex of its color's set. An independent set
containing the triple must avoid that set. Can we reserve the larger
of two outside sets for a rare color while ensuring that every
uncovered quartet excludes both sets?

Consider the \emph{Giraud cover} of a sign matrix $M$ on $A\times B$.
It consists of all quartets within either side and all rectangles of
product $+1$ \cite{Gir,S95}. A triple two-coloring is \emph{admissible}
if both colors occur on every uncovered quartet.

\begin{B}[Sharp biased links]
Suppose the side proportions tend to $p,q=1-p$, with $0\le p\le 1/2$,
and the cover density tends to $f(p)=p^4+q^4+3p^2q^2$ as the number
of vertices tends to infinity. In every admissible coloring, the lower
limit of the density of either designated color is at least
\[
 r(p)=p^3+\tfrac32pq^2,\qquad r(1/2)=5/16.
\]
Equality is attainable. Among general covers of five-sets, one can
strictly improve both coordinates of $(f(19/50),r(19/50))$.
\end{B}
With $A$ the smaller side, the extremal \emph{bit rule} designates all
$AAA$ triples and just those $ABB$ triples whose two entries in the
$A$-row agree. Multiplying a column by $-1$ preserves the cover but
can change the designated triples. Stability must therefore allow column switches.

\begin{Bprime}[Stability of biased links]
Under the split and cover hypotheses of Theorem~B, let $0<p\le1/2$.
Allow admissibility to fail on $o(n^4)$ uncovered quartets. If the
designated density converges to $r(p)$, then after individual column
sign changes all but $o(n^3)$ triples agree with the bit rule.
When $p=1/2$ one may first exchange the sides and transpose the matrix,
with the choice depending on $n$.
\end{Bprime}

The coloring may depend on the entire matrix. A signed four-cycle
estimate couples two local degrees. Equality determines them up to
a choice of side at each entry. We show that almost all entries make
the same choice, then recover the column signs from triples of columns.
Convergence matters here. A lower limit alone gives stability along
subsequences attaining it.

For arbitrary five-set covers, adjoining vertices bounds each color
at minimum cover density (Proposition~\ref{p:endpoint}). Conditional
on Wang's results \cite{Wang}, the sharp endpoint is $5/16$ and both
the cover and the coloring are stable there
(Corollary~\ref{c:wang}). The Giraud results above are self-contained.

\subsection{Finite clique orders}
We use Sidorenko's normalization
$t_*(k,r)=(k-1)^{r-1}t(k,r)/r!$ and $t_*(r)=c_r/r!$ \cite{S21}.
In particular $t_*(4)<0.637276047$.

\begin{C}[Four-uniform covers]
The strict bounds of Table~\ref{tab:finite} hold. In particular,
\[
 t(6,4)<0.153899873698,\quad t(7,4)\le\frac{74341}{860160},
 \quad t(8,4)<0.052522499400.
\]
For larger orders we have
\[
\begin{aligned}
 t(3m+1,4)&<0.635648104476/m^3 &&(m\ge3),\\
 t_*(k,4)&<0.698255613 &&(k\ge11),\\
 t_*(k,4)&<0.665014565<2/3 &&(k\ge47).
\end{aligned}
\]
\end{C}

Table~\ref{tab:finite} gives a strict improvement at each of
$6,7,8$ and $10,14,17,20,23$. Only the latter five indices appear
in \cite[Section 9]{S21} in the range $9\le k\le25$. We include the
other twelve intermediate values because covers of different capacities
can be combined. Figure~\ref{fig:finite} shows why this is useful.
The bounds fluctuate, and we assume no monotonicity of $t_*(k,4)$ in $k$.

\begin{table}[htbp]
\centering
\caption{Upper bounds for complete four-graphs. The two new columns
are rounded up. The last column reproduces the printed $t_*$ entry at
the same $k$ in \cite[Section 9]{S21}. A dash means no such entry.
A dagger marks a value for which the proof was omitted there.}
\label{tab:finite}
\medskip
\small
\renewcommand{\arraystretch}{1.07}
\begin{tabular}{@{}rlllr@{}}
\toprule
$k$ & Method & $t(k,4)<$ & $t_*(k,4)<$ & Printed $t_*$\\
\midrule
6 & Three destinations & $0.153899873698$ & $0.801561843$ & 0.802611\phantom{$^\dagger$}\\
7 & Circular words & $0.086426943825$ & $0.777842495$ & 0.778711\phantom{$^\dagger$}\\
8 & Pairs and pentagons & $0.052522499400$ & $0.750634054$ & 0.765046$^\dagger$\\
9 & Affine expansion & $0.034169330152$ & $0.728945710$ & ---\\
10 & Joined pentagons & $0.023542522388$ & $0.715104118$ & 0.729885$^\dagger$\\
11 & Affine expansion & $0.016758134707$ & $0.698255613$ & ---\\
12 & Affine expansion & $0.012362203988$ & $0.685587230$ & ---\\
13 & Finite tree slots & $0.009683438658$ & $0.697207584$ & ---\\
14 & Finite tree slots & $0.007469480880$ & $0.683768729$ & 0.725684$^\dagger$\\
15 & Finite tree slots & $0.005853158457$ & $0.669211117$ & ---\\
16 & Finite tree slots & $0.004836824206$ & $0.680178404$ & ---\\
17 & Finite tree slots & $0.003914463086$ & $0.668068367$ & 0.722438\phantom{$^\dagger$}\\
18 & Finite tree slots & $0.003285724931$ & $0.672615275$ & ---\\
19 & Finite tree slots & $0.002833152561$ & $0.688456073$ & ---\\
20 & Finite tree slots & $0.002292305232$ & $0.655121733$ & 0.715601\phantom{$^\dagger$}\\
21 & Finite tree slots & $0.001992074247$ & $0.664024749$ & ---\\
22 & Finite tree slots & $0.001756352745$ & $0.677732616$ & ---\\
23 & Finite tree slots & $0.001531237043$ & $0.679358835$ & 0.714739\phantom{$^\dagger$}\\
24 & Finite tree slots & $0.001302566529$ & $0.660346957$ & ---\\
25 & Finite tree slots & $0.001154532242$ & $0.665010572$ & ---\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Benchmarks and conventions}
The substitution $m=21,\lambda=3$ in \cite[Corollary 7.4]{S21}
gives $64^3\cdot66761163/1008^4=4238804/250047$ on the $c_4$
scale. For higher uniformity, $t(6,5)\le t(5,4)\le5/16$ and
$t(7,6)\le17/64$ give the other two comparisons \cite{S95}.
Sidorenko's later paper \cite[Sections 2--3]{S97} includes finite
constructions and estimates for growing uniformity. Its $t^*(r)$
in the multipartite problem is a different quantity.

To compare with codegree estimates, observe that the edge density
is the average normalized codegree and hence is at most the maximum.
It follows that $t(k,r)\le\tau(k,r)$ in
\cite[Section 2]{S18}. Formula (2.4) there gives the upper bounds
\[
 (r+b_d-1)^{r-1}2^{-d},\qquad
 b_d=\left\lfloor\sqrt{2^{d+1}-7/4}-1/2\right\rfloor,\quad d\ge1,
\]
on $c_r$. Their minima for $r=5,6$ are $300.125$ and $3888$,
respectively. To see this, check $1\le d\le8$ directly and use
$r+b_d-1\ge2^{d/2}$ for $d\ge9$.
Our comparisons concern the stated sources and formulas only.

Two details affect the finite benchmarks. The eight printed weights
in \cite[Example 3.4]{S21} sum to $0.99640$. Keeping the specified
targets and using the weights
\[
 (133722,133722,133722,133722,136570,130825,98858,98858)/999999
\]
gives a reweighted bound below $0.154101107883$ for $t(6,4)$.
For $k=7$ the comparison is $443/5120$, also quoted by
Kühn and Sauermann \cite[p.~2]{KS}. Section~\ref{sec:words}
explains a reversal in the triple rule in the arXiv version of
\cite{S21} and gives a correction at unchanged cost.

\term{From masses to covers}
Restricting a cover to a random subset shows that the minimum
fraction of $r$-sets needed on $n$ vertices is nondecreasing
in $n$ and hence has a limit. Taking
$j$ disjoint equal copies of a cover divides its limiting density by
$j^{r-1}$ and multiplies its capacity by $j$. For fixed $h$ and
$H\to\infty$, take $j=\lfloor H/h\rfloor$ and use $jh\le H$. This
proves $\lim_{H\to\infty}H^{r-1}t(H+1,r)=c_r$.

Throughout, we assign labels to vertices independently, with
probabilities proportional to the specified masses. We sample any
auxiliary randomness on a vertex or pair once and use it for every
subset containing that vertex or pair. If the capacity holds almost
surely, averaging gives, for each $n$, a realization whose edge
fraction is at most its expectation. We call the mass of an ordered random
$r$-tuple satisfying
an edge rule its \emph{ordered cost}, using distinct vertices even when
their labels coincide. With unnormalized total mass $X$ we divide by
$X^r$ at the end. For a transversal of disjoint parts the unordered
cost is the product of their masses and the ordered cost is $r!$ times
this product.

\term{Organization of the paper}
Section~\ref{sec:tree} proves Theorem~A and Section~\ref{sec:optimal}
determines the scope of the affine construction. Section~\ref{sec:sharp}
can be read independently. It proves Theorems~B and~B$'$, treats
the conditional endpoint and develops the links used later.
The proof of Theorem~C proceeds by clique order. Sections~\ref{sec:six}
and~\ref{sec:words} treat six and seven, Section~\ref{sec:pairs}
covers eight through twelve, and Section~\ref{sec:finite} combines
finite trees and smaller covers to reach all larger orders.
Appendix~\ref{app:seeds} lists the seeds and finite checks for
Theorem~A. Appendices~\ref{app:six} and~\ref{app:finite} give the
six-vertex and finite-tree parameters. Appendix~\ref{app:verify}
describes the arithmetic and formal verification.

\section{Tree slots and combs}\label{sec:tree}
An independent set can spread through a tree only by occupying both
children of a fork. If several forks lie in disjoint parts of the
construction, one edge rule can prevent them from branching
simultaneously. This lets us share the cost in capacity across many
trees. In even uniformity we use whole pairs of children, whereas in
uniformity five the freedom to choose a single child at one fork
favors a different shape of tree.

\subsection{One branch point per extra leaf}
Start with disjoint copies of small $r$-graphs, which we call seeds.
Replace each seed vertex by a class (a root) and recursively split each
class according to a binary tree. For every seed edge include all
transversals of its root classes.

Fix a vertex set and call a node occupied if its class meets the set.
A node is \emph{active} if both children are occupied. The basic
identity, illustrated in Figure~\ref{fig:slots}, holds in each tree.
\begin{equation}\label{eq:count}
 \#\{\text{occupied leaves}\}=\ind_{\{\text{root occupied}\}}
                              +\#\{\text{active nodes}\}.
\end{equation}
Indeed, the sum of the two child indicators equals the occupation
indicator of the parent plus its activity indicator. Summing over
the internal nodes cancels all occupation indicators except those
at the root and the leaves.

In the asymptotic constructions we cover every $r$-set with a repeated
leaf. If $x_\ell$ is the mass of leaf $\ell$, the union bound puts
the extra normalized cost at most
$\binom r2\max_\ell x_\ell/X$.
Independent sets of size at least $r$ then use distinct leaves.
By \eqref{eq:count} it suffices to add to the seed capacities a
bound on the number of active nodes. Smaller sets already fit these
budgets.

To impose such a bound, assign each internal node to one slot.
We require that the nodes in any one slot form an antichain, so
their classes are disjoint.

\begin{lemma}\label{l:slots}
For $r=2q$, include the transversals of the $2q$ children of every
$q$ distinct nodes in a slot. At most $q-1$ nodes in that slot can
be active on an independent set. Its unordered crossing cost is
$e_q((p_u)_{u\text{ in slot}})$, where $e_q$ is the elementary
symmetric polynomial and $p_u$ is the product of the two child masses.
No crossing edge is counted twice.
\end{lemma}
\begin{proof}
Since the children are disjoint, simultaneous activity of the chosen
nodes supplies a transversal. To count these edges, we must recover
the generating nodes from the edge alone. Look at the forest spanned
by its selected leaves. Each generator is a branch point with exactly
two selected leaves below it. Every other branch point joins at least
two whole pairs, by incomparability. This identifies the generators
and hence their slot, even when several pairs come from the same root.
Moreover, seed transversals use $2q$ roots and crossings use at most
$q$. We may therefore sum the products of the pair masses over
unordered choices of nodes, giving the claimed formula.
\end{proof}

\subsection{Balanced trees in uniformities four and six}
How can a slot receive forks of many different sizes without ever
receiving an ancestor and a descendant? Use a seed on $n$ roots of
unit mass and capacity $a$. Form $D$ cohorts indexed modulo $D$,
each with $M$ seeds and $B$ slots, where $t=B/M\in[1/2,1]$.
Halve every mass for $D$ levels. Send the nodes at depth $j$ of
cohort $i$ to the slots of cohort $i+j$, $0\le j<D$.
For a fixed receiving cohort, each depth now comes from a different
source cohort. Within a source all the incoming nodes lie at the
same depth, so every slot is an antichain. The capacity and total
mass are
\[
 H=D(aM+(q-1)B),\qquad X=DnM.
\]
For fixed $M,B$, the scaled repetition cost is
$O(D^{r-2}2^{-D})$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,x=1cm,y=1cm]
  \node[font=\small\bfseries] at (3.22,4.18) {(a) Occupation of one root};
  \node[font=\small\bfseries] at (10.82,4.18) {(b) The cyclic shift};
  \draw[guide] (7.05,.04) -- (7.05,4.35);
  \foreach \i in {0,...,7} \coordinate (l\i) at (.42+.8*\i,.93);
  \foreach \i in {0,...,3} \coordinate (b\i) at (.82+1.6*\i,1.78);
  \coordinate (a0) at (1.62,2.63);
  \coordinate (a1) at (4.82,2.63);
  \coordinate (r) at (3.22,3.48);
  \draw[ink!32] (b0)--(l1) (a1)--(b2) (l4)--(b2)--(l5) (b3)--(l7);
  \draw[ink,line width=1.05pt]
    (l0)--(b0)--(a0)--(r)--(a1)--(b3)--(l6)
    (a0)--(b1) (l2)--(b1)--(l3);
  \foreach \i in {1,4,5,7}
    \draw[ink!50,fill=white] (l\i) +(-.085,-.085) rectangle +(.085,.085);
  \foreach \i in {0,2,3,6}
    \fill[ink] (l\i) +(-.095,-.095) rectangle +(.095,.095);
  \foreach \v in {a1,b0,b2,b3}
    \draw[ink!65,fill=white] (\v) circle (2.2pt);
  \foreach \v in {r,a0,b1}
    \filldraw[draw=white,fill=ochre,line width=.7pt] (\v) circle (3.6pt);
  \fill[ink] (.41,.07) rectangle ++(.18,.18);
  \node[anchor=west] at (.68,.16) {4 occupied leaves};
  \fill[ochre] (3.93,.16) circle (3.1pt);
  \node[anchor=west] at (4.09,.16) {3 active forks};
  \node at (11.63,3.51) {Depth $j$};
  \node[rotate=90] at (8.13,1.51) {Source cohort $i$};
  \foreach \j in {0,1,2,3}{
    \node at (9.98+1.10*\j,2.96) {$\j$};
    \node at (9.02,2.38-.58*\j) {$\j$};
  }
  \foreach \i in {0,1,2,3}{
    \foreach \j in {0,1,2,3}{
      \pgfmathtruncatemacro{\dest}{mod(\i+\j,4)}
      \ifnum\dest=0
        \node[fill=pine,text=white,minimum width=1.06cm,minimum height=.54cm]
          at (9.98+1.10*\j,2.38-.58*\i) {\bfseries\dest};
      \else
        \node[fill=ink!6,minimum width=1.06cm,minimum height=.54cm]
          at (9.98+1.10*\j,2.38-.58*\i) {\dest};
      \fi
    }
  }
  \node at (11.63,.01) {Slot cohort $i+j\bmod 4$};
\end{tikzpicture}
\caption{Counting and sharing forks. In (a), the occupied root and
three active forks account for the four occupied leaves in
\eqref{eq:count}. In (b), the shaded zeros trace all contributions
to cohort zero. Each source contributes a single depth, so no slot
can contain both a node and its descendant. For $r=5$ we first
split off one thin strip at a time, producing a comb.}
\label{fig:slots}
\end{figure}

\term{Balancing the loads}
Within one slot write $P_i=\sum_u p_u^i$ and call $P_1$ its load.
At depth $j$ each new node contributes $4^{-j-1}$ to the load.
Measured in these units the old integer loads must be multiplied
by four. Within a class of slots, distribute the $nM2^j$ new units
so that the resulting loads differ by at most one, assigning the
ceilings to the earliest slots.

To see that this is possible, suppose the old minimum is $l$.
The new mean is at least $4l+4$ for both seeds below, while the
old maximum after multiplication is at most $4l+4$. Thus every
slot can be filled to the floor or ceiling of the new mean.
The final spread is at most $4^{-D}$. Summing over depths gives
the limiting $i$th power sum per root and the limiting load per
slot under this balancing rule,
\begin{equation}\label{eq:mom}
 \sum_{j\ge0}2^j4^{-i(j+1)}=\frac1{4^i-2},
 \qquad P_1\longrightarrow \frac n{2t}.
\end{equation}

\term{Four}
Label the roots $0,\ldots,7$ by their binary vectors in $\F_2^3$.
The planes $\Planes$ are the 14 four-subsets of sum zero. Every
triple has a unique completion. Among five points, two of the ten
pairs must have the same difference, since there are only seven
nonzero differences. These pairs are disjoint and form a plane.
The plane-free set $\{0,1,2,4\}$ shows that the capacity is exactly
four. Since $2e_2=P_1^2-P_2$, balancing minimizes the sum of squares
of the loads while leaving the total second moment fixed.
Adding the planes to the crossings gives the limiting scaled cost
\begin{equation}\label{eq:phi}
 \frac{24(4+t)^3}{8^4}
 \left[14+\frac12\left(\frac{16}{t}-\frac8{14}\right)\right]
 =\Ph(t).
\end{equation}
The sign of $\Ph'(t)$ is the sign of
$3(9/112)t^2+2(3/64)t-4(3/64)$. Its positive zero is $t_0$.
After taking the depth limit, let rational $t$ approach $t_0$.
The strict decimal bound already holds at $t=70865378927827/10^{14}$.

\term{Six}
Use the 132 hexads of an $S(5,6,12)$, listed in Appendix~\ref{app:seeds}.
Every seven-set contains a hexad and some six-sets contain none.
Here exact balancing loses a small saving. In the identity
$6e_3=P_1^3-3P_1P_2+2P_3$, the negative mixed term rewards putting
a slightly higher load in slots containing the largest forks.
We therefore keep the cohort shift but use two classes of slots, with
\[
 M=13000,\qquad D=128,\qquad B=7917=4000+3917 .
\]
The first 4000 slots in each cohort (class A) receive depth zero and
depths $j\ge7$. The other 3917 (class B) receive depths $1$ through $6$.
At each depth equalize the loads within the receiving class as above.
Class A starts with $12M/4000=39$ nodes per slot and still has equal
loads when it resumes. Class B starts empty and receives consecutive
levels. After the first active step in either class, each subsequent
active step thus begins with a spread of at most one in the previous
units, and the new mean increment exceeds four. In particular, all
increments are nonnegative.

For an exact count start each slot with integers $(U,V,T)=(0,0,0)$.
When it receives $k$ nodes at a level, including $k=0$ on idle levels,
replace these by
\[
 (4U+k,\,16V+k,\,64T+k).
\]
After $D$ steps the power sums are $U/4^D,V/16^D,T/64^D$.
Sum over the $B$ slots of one cohort, retaining the product $UV$
within each slot. With $H=D(6M+2B)$ and $X=12MD$ we obtain the
following finite bound, where the last term inside braces accounts
for repeated leaves.
\begin{equation}\label{eq:six}
 c_6\le H^5\left\{\frac{720D}{X^6}
 \left[132M+\frac{\sum (U^3-3UV+2T)}{6\cdot64^D}\right]
 +\frac{15}{X2^D}\right\}<1062.475139 .
\end{equation}

\subsection{Five by peeling strips}\label{sec:comb}
At three active nodes a five-edge can use both children of two nodes
and just one child of the third. We can decide which child to take
after seeing all three masses. A comb makes this choice particularly
effective. Each fork splits off a thin strip of the same mass, so we
can omit the largest of the three remainders.

Take $L$ divisible by $1000$, $M=L^2$, and put
\[
 m=714/1000,\qquad t=1178/1000,\qquad \delta=1/L.
\]
Use $M$ isolated roots of mass one and $mM$ copies of the 13-point
99-edge seed $\mathcal S$ of capacity six in Appendix~\ref{app:seeds}.
In hexadecimal order $0,\ldots,\mathtt c$ give its roots masses
\[
 (x_i)=\frac1{1000}(222,205,241,224,246,257,204,241,224,271,210,246,284).
\]
Write $A=1+m\sum_i x_i$, so $X=AM$. Each root has mass at most one
and consists of whole strips. Peel off a strip of mass $\delta$
at each step until one strip remains. Refine
every strip, including the last one, by $D$ equal binary levels.

\term{Random assignment of slots}
Assign nodes to $S=tM$ slots in parent-first order, each time choosing
uniformly with fresh randomness among slots unused by ancestors.
There are at least $S-L-D$ choices, assumed positive. For any three
specified nodes the probability of sharing a slot is at most
$(S-L-D)^{-2}$. Indeed, condition on the full past just before exposing
the second node and again before exposing the third. This argument
also allows the nodes to have common ancestors.

For each triple of nodes in a slot, mark one of them. Take a single
designated child there and both children at the other two nodes. Cover every
transversal
of those five parts. Among three peeling nodes mark the one with
largest remaining mass and take its strip. In a mixed triple mark
a peeling node and take its strip. For three refinement nodes mark
any one and take its left half. Break ties in a fixed order. If all
three nodes were active, they would supply a transversal. Thus the
capacity is
\[
 H=M(1+6m+2t).
\]

\term{The cost of three peels}
If a peel leaves mass $x$, the pair mass at that node is $\delta x$.
The cost of a triple of such nodes is $\delta^3$ times the product of
the two smallest remainders. Since this product is increasing in each
coordinate, we obtain an upper bound by averaging over boxes.
Replace each lower endpoint $x$ by its interval
$[x,x+\delta]$, include the final strips and repeated indices in the
upper sum, and divide the ordered integral by six. Sorting by the
largest coordinate gives a total at most $M^3 I/6$, before we
account for the probability of sharing a slot, where
\begin{align*}
 H_0(z)&=1+m\sum_i\ind_{\{z\le x_i\}},\\
 I&=3\int_0^1 H_0(z)\left(\int_0^z yH_0(y)\,dy\right)^2 dz .
\end{align*}
Here $H_0(z)$ counts roots reaching height $z$, per $M$.
Twice the inner integral is $z^2+m\sum_i\min(z,x_i)^2$.
Between consecutive distinct breakpoints in $\{0,1\}\cup\{x_i\}$
the outer integrand is thus a quartic. Integrating piece by piece
and writing $MC_0$ for the unordered seed cost, we obtain
\[
 I=\frac{107388549663943150601703}{156250000000000000000000},
 \qquad
 C_0=m\sum_{e\in\mathcal S}\prod_{i\in e}x_i
 =\frac{25657067851126341}{500000000000000000}.
\]

\term{Refinements and repetitions}
In units of $M$, the peeling markers have total mass at most $A$.
The pair masses sum to at most $P=(1+m\sum_i x_i^2)/2$, with at most
$R=A/(2L)$ coming from refinements. Both pair bounds follow by summing the identity
$2ab=(a+b)^2-a^2-b^2$. In either kind of mixed triple we can put the
peeling marker first and a refinement pair last, leaving an arbitrary
pair in the middle. Thus $APR$ covers both
mixed cases in units of $M^3$. The refinement markers sum to $DA/2$
per $M$, giving a further bound $DAR^2/2$. Consequently the expected
scaled cost is at most
\begin{equation}\label{eq:finitecomb}
 \frac{120(1+6m+2t)^4}{A^5}
 \left[C_0+\frac{I/6+APR+DAR^2/2}{(t-(L+D)/M)^2}\right]
 +\frac{10H^4}{AML2^D}.
\end{equation}
At $L=10^9$, $D=256$ this is below $164.239615$, including the cost
of repeated leaves. Some slot assignment attains at most the average.
Taking instead $D=L\to\infty$ through multiples of 1000 gives
\[
 c_5\le\frac{120(1+6m+2t)^4}{A^5}
         \left(C_0+\frac{I}{6t^2}\right)<164.239612 .
\]
This completes the proof of Theorem~A.

\section{Optimality in the weighted affine model}\label{sec:optimal}
Could unequal roots or uneven splits improve the four-uniform
construction? A direct comparison of slot loads runs into trouble
when one fork alone exceeds the desired average. We replace the
quadratic contribution of a fork by a function that becomes constant
above that threshold. This separates the slots from the trees and
reduces the remaining question to an inequality on one affine seed.

\begin{Aprime}[Weighted affine optimum]
Use $m$ copies of the plane system on $\F_2^3$, $s$ isolated roots,
arbitrary nonnegative root masses and arbitrary binary refinements.
Include all plane transversals and all collisions of two distinct nodes
in each of $b$ antichain slots, as in Section~\ref{sec:tree}.
Charge $H=4m+s+b$. Normalize total mass $X$ by $X/H=8/(4+t_0)$.
If the leaf masses satisfy $\sum_\ell x_\ell^2=o(H)$, the infimum
over these sequences of the lower limit of the scaled cost
$24H^3 C/X^4$ is $\Ph(t_0)$, where $C$ is the unordered edge mass.
\end{Aprime}
This theorem concerns a fixed charge and fixed edge rules.
It leaves the unrestricted value of $c_4$ open.

\subsection{From slots to bounded root masses}
Set $\lambda=48/7+W$, so $W^2-2W=144/7$, and define
\[
 F(p)=Wp-p^2/2+(p-W)_+^2/2,\qquad
 h(x)=Wx^2/2-x^4/28-\lambda x,
\]
where $u_+=\max(u,0)$. For any slot of load $L=\sum p_u$,
\begin{equation}\label{eq:potential}
 \frac{L^2-\sum p_u^2}{2}\ \ge\ \sum F(p_u)-W^2/2.
\end{equation}
To see this, expand both sides and cancel the common terms. What
remains is $(L-W)^2\ge\sum(p_u-W)_+^2$. If any summand is positive,
$L-W$ dominates the sum of all positive excesses.

The right side of \eqref{eq:potential} lets us regroup the forks by
root. The next lemma associates a bounded mass to each root, however
large its original mass. The fact that the mass can only decrease
will be important when we put the planes back.

\begin{lemma}\label{l:tree}
For any finite binary tree of mass $x$ there is a $y\in[0,\min(x,5)]$
such that
\[
 \sum_{u\ {\rm internal}} F(p_u)-\lambda x
                 +\frac W2\sum_{\ell\ {\rm leaf}}x_\ell^2\ge h(y).
\]
\end{lemma}
\begin{proof}
For $x\le5$ we take $y=x$. The leaf case is immediate. At a fork of
masses $a,b$, add the two inductive inequalities and use
$F(ab)\ge Wab-(ab)^2/2$. The required comparison of fourth powers
is exactly
\begin{equation}\label{eq:fork}
 (a+b)^4-a^4-b^4-14a^2b^2=4ab(a-b)^2.
\end{equation}

\smallskip
\noindent\emph{Larger masses.}
For a leaf of mass $x>5$ take $y=0$, since $Wx/2>\lambda$.
At a fork of mass $x>5$ with $a\ge b$, retain the $y$ supplied by
the larger child. We need only show that the contribution of the
smaller child together with $F(ab)$ is nonnegative. If $ab\ge W$,
the constant value $F(ab)=W^2/2$ suffices by the inequality
\[
 h(z)+W^2/2\ge0\qquad(0\le z\le5).
\]
Otherwise $b<\sqrt W<5/2$. The smaller child has $y=b$ and
$F$ is nondecreasing. As $(5-b)b\le ab<W$, it suffices that
\[
 h(b)+W(5-b)b-((5-b)b)^2/2\ge0\qquad(0\le b\le5/2).
\]

\smallskip
\noindent\emph{Checking the two signs.}
We give rational lower bounds so that the check is exact. Put $w=141/25<W$ and
$\lambda_+=1251/100>\lambda$. Lower bounds for the first expression
and the second divided by $b>0$ are respectively
\[
 w^2/2-\lambda_+z+wz^2/2-z^4/28,\qquad
 5w-\lambda_+-(w+25)b/2+5b^2-15b^3/28.
\]
Divide each interval into five equal pieces and parametrize each
piece affinely by $v\in[0,1]$. For $\sum_{j=0}^n a_jv^j$ the Bernstein
coefficients are $\sum_{j\le i}a_j\binom ij/\binom nj$,
$0\le i\le n$. Their minima over the pieces are $50661/70000$ and
$1509/5600$, respectively. Since the Bernstein basis is nonnegative
and sums to one, these are lower bounds on the respective polynomials.
At $b=0$ the undivided expression vanishes.
\end{proof}

\subsection{The affine inequality}
Write $E(y)=\sum_{e\in\Planes}\prod_{i\in e}y_i$ for the unordered
mass of the plane transversals. We now balance this mass against the
eight root contributions. The equality case to keep in view is the
assignment of unit mass to every root.

\begin{lemma}\label{l:poly}
On $[0,5]^8$ we have
\[
 E(y)+\sum_{i=0}^7 h(y_i)+2W^2\ge0.
\]
\end{lemma}
\begin{proof}
The left side vanishes at $\mathbf1$. Subtract that value and use
$W^2-2W=144/7$. The only remaining occurrence of $W$ is in
$(W/2)\sum_i(y_i-1)^2$. It therefore suffices to certify
\begin{equation}\label{eq:poly}
 Q(y)=E(y)-\frac{96}7-\frac1{28}\sum_i y_i^4
 -\frac{48}7\sum_i(y_i-1)+\frac{141}{50}\sum_i(y_i-1)^2\ge0 .
\end{equation}

\smallskip
\noindent\emph{Reduction to simplices.}
The rational coefficient in \eqref{eq:poly} lets us carry out the
entire subdivision test using integer lower bounds. Sorting the coordinates
places the domain in a single simplex, but may change the plane
system. Applying all $8!$ permutations to the planes and removing
duplicates gives 30 systems. For each system the ordered
domain is the simplex with vertices $V_i=(0^i,5^{8-i})$, $0\le i\le8$,
where exponents denote repetitions.

\smallskip
\noindent\emph{A lower bound on each simplex.}
Polarize $Q$ to a symmetric function of four vector arguments, affine
in each. For each monomial, pad the product to degree four with
factors of one and average over the 24 assignments of its factors
to the arguments. On the diagonal this gives $Q$. The advantage is
that expanding all four arguments in barycentric coordinates gives
a convex combination of values on four-tuples of vertices.
It is therefore enough to certify that all these values are nonnegative.

We store the values on the $\binom{12}4=495$ four-multisets of
vertices, multiplied by $24\cdot700\cdot5^4\cdot2^{12}$. The initial
entries are integers. If all entries are nonnegative, the simplex
is certified.

\smallskip
\noindent\emph{Subdivision and rounding.}
A negative entry need not indicate that the polynomial itself
takes a negative value. When such an entry occurs, split the simplex
as follows, keeping the vertex indices unchanged in the children. Write
$\sigma_i$ for the sum of the coordinates of $V_i$.
\begin{itemize}
\item If there are vertices on both sides of $\sigma=8$, take the
first with $\sigma_i>8$ and the last with $\sigma_j<8$. Cut their
edge at $\sigma=8$.
\item Otherwise take the lexicographically first multiset attaining
the least stored value. Bisect a longest edge among its vertices,
taking the first pair in lexicographic order in a tie.
\end{itemize}
Replace $V_i$ by the cut point in one child and $V_j$ in the other.
The two children cover the original simplex. To update entries for
a replacement $V_i\gets(aV_i+bV_j)/(a+b)$, perform four simultaneous
passes. On pass $k=1,\ldots,4$, for each multiset $S$ containing at
least $k$ copies of $i$, use the preceding array $U$ to set
\[
 U_{\rm new}(S)=
 \left\lfloor\frac{aU(S)+bU(S-\{i\}+\{j\})}{a+b}\right\rfloor .
\]
Leave the other entries unchanged. This interpolates one occurrence
per pass. Rounding down preserves lower bounds because the weights
are nonnegative. Vertices themselves remain exact rationals.

The recursion on the 30 systems ends with $19\,692$ certified
simplices, at maximum depth 15. Appendix~\ref{app:verify} gives
the replay instructions.
\end{proof}

\begin{proof}[Conclusion of Theorem A$'$]
By Lemma~\ref{l:tree} we may associate a bounded mass to every
root. Replacing the original masses by these smaller ones can only
decrease the plane polynomial, which is coordinatewise nondecreasing.
Apply Lemma~\ref{l:poly} to each seed and use $h(y)\ge-W^2/2$ for
each isolated root. The resulting penalties account for four units
per seed and one per isolated root. Summing \eqref{eq:potential}
adds one unit per slot, giving
\[
 C+\frac W2\sum_\ell x_\ell^2\ge\lambda X-HW^2/2 .
\]
Multiply by $24H^3/X^4$. With the prescribed normalization the
right side becomes $\Ph(t_0)$, and the leaf term tends to zero.

\smallskip
\noindent\emph{Attainment in the limit.}
The balanced trees of \eqref{eq:phi} have squared leaf
sum $8MD\,2^{-D}$ before rescaling. Rescale to the prescribed $X/H$
and take a diagonal sequence with $t\to t_0$. This gives equality
in the limit, also if one includes the repetition penalty.
\end{proof}

\subsection{What if some slots are underused?}
The fixed charge in Theorem~A$'$ counts even an almost empty slot
as a full unit. To work with the independence number itself we will
charge such a slot in proportion to its load. The issue is whether
these charges can all be realized in a single independent set.

Represent affine root
$v$ by $(1,v)$ in its seed's own four-dimensional binary summand.
Give each isolated root its own free direction. Write $\operatorname{rk}$
for rank in this direct sum. The four-element bases in each affine
summand are exactly the plane-free four-sets.

\begin{prop}[True independence number]\label{p:alpha}
In the model of Theorem~A$'$, let $\alpha$ be the independence number
of the finite graph on distinct leaves, including zero-mass leaves,
with just the plane and collision edges. Normalize $X/\alpha=8/(4+t_0)$.
Suppose every root set $U$ satisfies
\[
 \sum_{v\in U} x_v^2\le W\operatorname{rk}(U).
\]
It suffices that the normalized masses be at most $\sqrt{W/2}$ on
affine roots and $\sqrt W$ on isolated roots. For slot loads $L_i$
put $z_i=\min(1,2L_i/W)$ and $Z=\sum_i z_i$. Then
\[
 \alpha\ge4m+s+\lceil Z\rceil,\qquad
 C+\frac W2\sum_\ell x_\ell^2\ge\lambda X-\alpha W^2/2 .
\]
In particular, if $\sum_\ell x_\ell^2=o(\alpha)$, then
$\liminf 24\alpha^3C/X^4\ge\Ph(t_0)$.
\end{prop}
\begin{proof}
The basis $\{0,1,2,4\}$ and its complement partition each affine
seed, so a subset has rank at least half its size. This proves
sufficiency of the mass bounds. For a set $J$ of slots let $U$ be
all roots supplying them. Telescoping once per root gives
\[
 \sum_{i\in J}z_i\le\frac2W\sum_{i\in J}L_i
 \le\frac1W\sum_{v\in U}x_v^2\le\operatorname{rk}(U).
\]
The integer deficit $|J|-\operatorname{rk}(U)$ is at most
$\sum_{i\in J}(1-z_i)\le b-Z$. Give every slot access to the same
$b-\lceil Z\rceil$ independent dummy vectors in new directions.
Every nonempty family of slots now sees rank at least its size.

\smallskip
\noindent\emph{Choosing representatives.}
We show that the slots admit independent representatives by
induction on the number of slots, the cases zero and one being immediate.
Match any nonempty proper subfamily attaining equality first.
Its representatives span all its available vectors. In the quotient
by this span the rank condition for each remaining subfamily follows
by adjoining the tight subfamily before projecting. If no such tight
subfamily exists, match one slot to any nonzero vector and project
it away. Each remaining nonempty subfamily can afford the loss of
one dimension.

Discard the dummies. At least $\lceil Z\rceil$ slots still have
representatives. Extend the corresponding roots to bases in all
summands. For each represented root choose two leaves separated at a
node in its assigned slot, and choose one leaf at every other basis
root. The only active nodes are the selected ones in distinct slots.
The support contains no plane. This proves the bound on $\alpha$.

\smallskip
\noindent\emph{Charging by load.}
In \eqref{eq:potential} replace the slot penalty $W^2/2$ by
$z_iW^2/2$. For $z_i=1$ nothing changes. Otherwise
$\sum_{u\in i} F(p_u)\le WL_i=z_iW^2/2$, and the collision cost
is nonnegative. Summing as in Theorem~A$'$ gives
\[
 C+\frac W2\sum_\ell x_\ell^2
 \ge\lambda X-(4m+s+Z)W^2/2\ge\lambda X-\alpha W^2/2 .
\]
Multiplying by $24\alpha^3/X^4$ proves the scaled assertion.
\end{proof}
\term{Sharpness}
The balanced trees attain this limit. Before rescaling, their loads
tend uniformly to $4/t_0=W$. Thus eventually every $z_i=1$ and the
same matching gives $\alpha=4m+b$. The normalizing factor tends
to one, so the mass bounds hold after rescaling.

\term{Unit roots}
For $m$ affine seeds with unit roots and no isolated roots this recovers
$\liminf 24\alpha^3 C/(8m)^4\ge\Ph(t_0)$ if
$\sum_\ell x_\ell^2=o(m)$. Indeed $\alpha\ge4m$ by choosing one leaf
per basis root. If $\alpha<6m$, the normalizing factor
$\alpha/((4+t_0)m)$ is below $3/2<\sqrt{W/2}$, and scaling leaves
the ratio unchanged. For $\alpha\ge6m$ the $14m$ planes alone give
$24\cdot6^3\cdot14/8^4>\Ph(t_0)$.

\term{Individual edge deletions}
Still with unit roots and no isolated roots, the roots supplying
slots $J$ have rank at least $\sum_{i\in J}L_i$, since each root
supplies pair mass at most $1/2$.
If every load is at least three,
deleting any one collision edge destroys the capacity bound $4m+b$.
To see this, force its four leaves and reserve its slot. If they lie in one root,
reserve also the slot of the fork separating the two pairs. This is
a different slot by incomparability. These are all the active forks
on the forced leaves. Modulo the one or two forced roots, any $j\ge1$
of the remaining slots see rank at least $3j-2\ge j$. We can therefore match
these slots,
complete the root bases and choose leaves as above. Exactly one slot
has two active nodes. Their four children each contain one selected
leaf, so the only edge on the resulting $4m+b+1$ leaves is the
prescribed collision.

If every load is at least five, deleting any one plane transversal
also destroys the capacity bound. Force its four leaves and one leaf at a fifth
root in
the same seed. This support contains exactly one plane, since two
distinct planes meet in at most two points. Project away this seed.
Any $j\ge1$ slots still see rank at least $5j-4\ge j$, so all slots
can be filled on the other seeds. Again there are $4m+b+1$ leaves
with just the prescribed edge.

\section{Sharpness and stability of biased links}\label{sec:sharp}
A quartet with three vertices on one side tests how often a color
occurs around a single vertex on the other side. A rectangle tests
the two sides together. The key to sharpness is to combine the two
tests in a single identity whose nonnegative terms also describe
near equality. We begin by seeing what these tests ask of the bit rule.

Every five-set in a Giraud cover contains an edge. Unless four
vertices lie on one side, we may transpose if necessary and look at
three rows and two columns. Two rows have the same product on those
columns, giving an even rectangle.

There are three types of uncovered quartets to check for the bit
rule. An $AAAB$ contains both $AAA$ and $AAB$. An $ABBB$ contains
$BBB$, and two of the three entries in its row must agree. Finally,
an odd rectangle has exactly one equal row and also contains $AAB$.
Each type therefore sees both colors. The last case illustrates why
the cover alone does not determine the coloring. A column flip can
switch the designated row while preserving all rectangle products.
For example, flipping column $j$ gives
\[
 \begin{array}{c|cc|c}
       & b&j &\text{designated }ABB\\ \hline
 a & +&+ & \text{yes}\\
 i & +&- & \text{no}
 \end{array}
 \qquad\qquad
 \begin{array}{c|cc|c}
       & b&j &\text{designated }ABB\\ \hline
 a & +&- & \text{no}\\
 i & +&+ & \text{yes}
 \end{array}
\]
On a single odd rectangle either choice works. The issue is consistency.
The same column occurs in many rectangles, and a switch made for one
of them changes the rule on all the others containing that column.
We will show that near equality forces these choices to agree up to
a negligible number of errors.

\subsection{One identity for all splits}
\begin{proof}[Proof of the sharp bound in Theorem B]
Take both sides nonempty for the finite estimate.
Draw vertices independently with replacement from the indicated sides.
Extend the designated-color indicator by one on repeated pure triples
and zero on repeated mixed triples. Write $X,Y,U(a,i,b),V(b,j,a)$
for its $AAA,BBB,AAB,BBA$ values, respectively, with $a,i\in A$,
$b,j\in B$. Denote their means by $x,y,u,v$. At $(a,b)$ put
$d=\E_i U(a,i,b)$, $e=\E_j V(b,j,a)$.

Consider first a quartet of type $AAAB$, and let $k$ count its
designated mixed triples. Checking
$k=0,1,2,3$ gives $X+k\ge1+\frac23\binom k2$ by the hitting
condition. On repetitions $X=1$ and $k=0$ or $2$, so the inequality
still holds. Each of the three pair products in
the binomial has mean $\E d^2$. Interchanging sides gives
\begin{equation}\label{eq:wedge}
 W_A=x+3u-1-2\E d^2\ge0,\qquad W_B=y+3v-1-2\E e^2\ge0.
\end{equation}

\smallskip
\noindent\emph{Coupling the degrees.}
The wedges constrain each side separately. We couple them using
odd rectangles. Write $\chi=M(a,b)M(a,j)M(i,b)M(i,j)$ and
$\rho=\E\chi=\E_{a,i}(\E_j M(a,j)M(i,j))^2$. For signs $F,G$,
Cauchy--Schwarz first in $j$ and then in $(a,i)$ gives
\[
 |\E_{i,j}M(i,j)F(i)G(j)|^2
 \le\E_{a,i}F(a)F(i)\E_j M(a,j)M(i,j)\le\sqrt\rho .
\]
Write $U_1=U(a,i,b)$ and $U_2=U(a,i,j)$ for the two column
indicators, $V_1=V(b,j,a)$ and $V_2=V(b,j,i)$ for the row indicators.
The advantage of pairing opposite sides is that, on an odd rectangle,
$(1-U_1-U_2)(1-V_1-V_2)\le0$. Indeed, a positive product would require
all four triples to have the same color. Multiply by $1-\chi$ and average. By
symmetry of the four
corners this says $\E(1-\chi)(1-2U_1)(1-2V_1)\le0$, choosing the
indicators at $(a,b)$. Given that corner the term without $\chi$
factors by independence of $i,j$. In the term with $\chi$, the factors
other than $M(i,j)$ separate into a fixed sign and signs of $i$ and
$j$, so the preceding estimate applies. Thus
\begin{equation}\label{eq:couple}
 K=(1-2d)(1-2e),\qquad \E K\le\delta=\rho^{1/4}.
\end{equation}

\smallskip
\noindent\emph{Accounting for the split.}
Weight each triple according to how many of its vertices lie on
the second side. Set $R(s)=x+3su+s^3y+3s^2v$ and $S=d+e-1/2$.
For $s=1+t$, $t\ge0$, use the scalar coefficients
\[
 a=\min(3t,2),\qquad b=3s^2-3-a,\qquad c=3t-a,\qquad g=t^3-3t+a .
\]
They are nonnegative, since $b\ge3t+3t^2$ and
$g=\min(t^3,(t-1)^2(t+2))$. The same two wedge terms now appear for every split.
\begin{equation}\label{eq:slack}
\begin{aligned}
 &R(s)-1-\tfrac32s^2+(1+a/2)\E K\\
 &\quad=W_A+(1+b)W_B+2\E(d+e-\tfrac12)^2\\
 &\qquad{}+2b\E(e-\tfrac12)^2+2a\E(de)+cu+gy\ \ge0 .
\end{aligned}
\end{equation}
To verify the identity, separate the change from the balanced case
as $R(s)-R(1)=a(u+v)+b(y+v)+cu+gy$ and substitute
\begin{align*}
 R(1)&=\tfrac52+W_A+W_B+2\E S^2-\E K,\\
 y+v&=\tfrac12+W_B+2\E(e-\tfrac12)^2,\qquad
 u+v=\tfrac12(1-\E K)+2\E(de).
\end{align*}
Since $1+a/2\le2$, \eqref{eq:couple} gives the finite estimate
\begin{equation}\label{eq:lean}
 R(s)+2\delta\ge R(s)+(1+a/2)\delta\ge1+\tfrac32s^2 .
\end{equation}

\smallskip
\noindent\emph{Passing to the limit.}
Order the sides by size, with proportions $p_n\le q_n$.
For four independent draws from the whole vertex set the probability
of the cover rule is
\begin{equation}\label{eq:coverdensity}
 f(p_n)+3p_n^2q_n^2\rho ,
\end{equation}
since a rectangle is even with probability $(1+\rho)/2$.
Take the correction as zero for an empty side. This differs from
the distinct-vertex density by at most $6/n$, the probability bound
for a repetition. For $p>0$ the density hypothesis therefore gives
$\rho=o(1)$. With $s=q_n/p_n$ the designated density is
$p_n^3R(s)+O(1/n)$. Multiplying \eqref{eq:lean} by $p_n^3$ proves
the lower bound. At $p=0$ it is immediate.

To see that the hypotheses are attainable, take independent fair
matrix signs. Disjoint samples are independent, so the second moment
method gives the required limiting cover density. In fact the bit rule
attains the bound on every sequence in the theorem. For $p>0$ the sign test
with the sign of the row
mean and the constant column sign gives
$\E_a(\E_b M(a,b))^2\le\E_a|\E_b M(a,b)|\le\delta$.
Thus the equal-row fraction tends to $1/2$. At $p=0$ the designated
density tends to zero.
\end{proof}

\subsection{Recovering the extremal coloring}
The identity first restricts the two degrees at a typical matrix
entry to one of two possibilities. We will recognize the same choice
from the row alone and from the column alone. Since a random row and
a random column are independent, the choice must be nearly constant.
A final consistency argument recovers the column signs.

\begin{proof}[Proof of Theorem B$'$]
\emph{Step 1. Local equality.}
Both sides have linear size. In each ordered type an exceptional
quartet contributes at most 24 orderings out of $\Theta(n^4)$ samples.
Thus $W_A,W_B\ge-o(1)$ and $\E K\le\delta+o(1)=o(1)$, since
$1-\chi\le2$ and \eqref{eq:coverdensity} still gives $\rho=o(1)$.
The equality in \eqref{eq:slack} is algebraic and remains exact.
For $s=q_n/p_n$ the coefficients stay bounded, and convergence of
the designated density gives $R(s)=1+\tfrac32s^2+o(1)$.
The left side of \eqref{eq:slack} is at most $o(1)$ and the right
side at least $-o(1)$. Hence
\[
 \E K=o(1),\qquad W_A,W_B=o(1),\qquad \E S^2=o(1).
\]
Only coefficients bounded below by one enter this deduction.
At $t=0$ all four added coefficients vanish. The coefficient $c$
is zero up to and including the switch $t=2/3$, and $g$ vanishes
again at $t=1$. Neither wedge slack nor the square in $S$ disappears
at any of these values.

Returning to the balanced identity, we find that $R(1)=5/2+o(1)$ and, since
$\E K=-2\E S+4\E(de)$, also $\E(de)=o(1)$.
On $[0,1]^2$ the only zeros of $S^2+de$ are
$(0,1/2)$ and $(1/2,0)$. By compactness and Markov's inequality,
all but a vanishing fraction of corners lie within $o(1)$ of one
of these two orientations.

\smallskip
\noindent\emph{Step 2. A common orientation.}
To read the orientation from a row we return to the wedge inequality
before averaging. On an $AAAB$ sample the pointwise wedge slack for $k=0,1,2,3$
is respectively $X-1,X,X+1/3,X$. Away from exceptions and repetitions
it is nonnegative, and a failure of $X=\ind_{\{k=0\}}$ costs at least
one. Since $W_A=o(1)$ and the omitted contribution is $o(1)$, this
equivalence fails with probability $o(1)$.

For a corner $(a,b)$ let $\epsilon_{ab}$ be that conditional failure
probability over independent $i,\ell\in A$, and put
$X_a=\E_{i,\ell}X(a,i,\ell)$. Then
\begin{equation}\label{eq:orientation}
 1-2d(a,b)-\E_i d(i,b)-\epsilon_{ab}
 \le X_a\le (1-d(a,b))^2+\epsilon_{ab}.
\end{equation}
For the lower bound take a union bound over the three mixed triples,
using $\E_{i,\ell}U(i,\ell,b)=\E_i d(i,b)$. For the upper bound
drop the condition on $U(i,\ell,b)$. The other two avoidance events
are independent given $a,b$. Adding the error on both sides lets us
keep the original independent draws throughout. Markov's inequality
at threshold $\sqrt{\E\epsilon_{ab}}$ gives $\epsilon_{ab}=o(1)$
off a vanishing fraction of corners, trivially so for zero mean.
Moreover, since $e\ge0$,
\[
 \E(d-\tfrac12)_+\le\E|d+e-\tfrac12|=o(1).
\]
Applying Markov to $\E_i(d(i,b)-1/2)_+$ gives
$\E_i d(i,b)\le1/2+o(1)$ for almost all $b$.

Consequently $d=o(1)$ implies $X_a\ge1/2-o(1)$ at good corners,
whereas $d=1/2+o(1)$ implies $X_a\le1/4+o(1)$. The test $X_a>3/8$
predicts the first orientation from the row alone. Exchanging sides
gives the test $Y_b<3/8$ from the column alone, with $Y_b$ defined
analogously. The two tests agree at almost every corner, yet
their predictions are independent. If their positive probabilities are $P,Q$,
their disagreement
$P(1-Q)+(1-P)Q=o(1)$ dominates both $\min(P,1-P)$ and
$\min(Q,1-Q)$. It follows that the two tests have the same majority outcome and
that almost all corners have a common orientation.

In the first orientation $u=o(1)$ and $v=1/2+o(1)$.
The tight wedges give $x=1-o(1)$ and $y=o(1)$. The reverse
orientation exchanges the sides. For $p<q$ its limiting excess is
\[
 q^3+\tfrac32qp^2-p^3-\tfrac32pq^2
 =(q-p)(p^2+q^2-pq/2)>0,
\]
excluding even a subsequence of such reversals. At balance we may transpose
when necessary, making the choice separately for each $n$.

\smallskip
\noindent\emph{Step 3. Recovering the column signs.}
The orientation fixes the pure triples and the $AAB$ triples up to
$o(n^3)$ errors. To recover $ABB$, first find a sign for each column
pair and then show that it is the product of two column signs.

For columns $b,j$ put $P_a=M(a,b)M(a,j)$ and $\mu_{bj}=\E_a P_a$.
Independently sampling a second row shows, including diagonals,
\[
 \E_{b,j}\mu_{bj}^2=\E_{a,i,b,j}M(a,b)M(a,j)M(i,b)M(i,j)=\rho .
\]
Hence $\E|\mu_{bj}|\le\sqrt\rho=o(1)$, so the two signs each
occupy $1/2+o(1)$ of the rows for almost every pair.
Let $r_+,r_-$ be the fractions
of all rows with $V(b,j,a)=0$ and $P_a=+1,-1$, respectively.
Two such rows of opposite signs form an odd rectangle. Unless
exceptional it must have a designated $AAB$, so
\[
 2\E r_+r_-\le2u+o(1)=o(1).
\]
Choose $\tau_{bj}$ as the sign with \emph{fewer undesignated rows},
breaking ties by $+1$. Write $m_0=\min(r_+,r_-)$ and
$m_1=\max(r_+,r_-)$. Then $\E m_0\le\sqrt{\E r_+r_-}=o(1)$ and
$\E m_1=1-v-\E m_0=1/2+o(1)$. The prediction
\[
 V(b,j,a)=\ind_{\{P_a=\tau_{bj}\}}
\]
makes errors on the $m_0$ undesignated rows of the chosen sign
and on the designated rows of the other sign. Its mean error $\eta$
therefore satisfies
\[
 \eta\le\E\big[m_0+(1+|\mu_{bj}|)/2-m_1\big]=o(1).
\]

It remains to check that these pairwise choices are consistent.
A necessary condition for exact factorization is that the signs
around every triangle multiply to one. We show that almost all
triangles pass this test.

For three columns take their cyclic pair products $P_1,P_2,P_3$
in a random row. Their product is one. For each pattern $\sigma$
of product one, expansion gives
\[
 \Pr_a(P=\sigma)=\tfrac18\E_a\prod_{i=1}^3(1+\sigma_iP_i)
 =\frac{1+\sum_{i=1}^3\sigma_i\E_a P_i}{4}.
\]
In particular all four allowable patterns have probability
$1/4+o(1)$ on almost all column triples.
Let $\mathcal N$ be the event that the three corresponding signs
$\tau_i$ have negative product. On $\mathcal N$ the all-opposite
pattern $\sigma_i=-\tau_i$ has product one. Except for prediction
errors it gives three undesignated $ABB$ triples. Every distinct
$ABBB$ is uncovered, so its $BBB$ must then be designated unless
the quartet is exceptional. The pattern formula bounds the probability from below,
and a union bound over errors bounds it from above. Thus
\[
 \frac{\Pr(\mathcal N)-3\sqrt\rho}{4}
 \le \Pr(\mathcal N,\ P=-\tau)
 \le y+3\eta+o(1).
\]
Here $\tau=(\tau_1,\tau_2,\tau_3)$ and the last error includes both
exceptional quartets and repetitions. As $y=o(1)$, this forces
$\Pr(\mathcal N)=o(1)$ without any independence assumption on $Y$.

We can now turn signs on pairs into signs on individual columns.
By averaging choose an anchor column $b_0$ in only $o(n^2)$ negative
triangles. Put $\theta_{b_0}=1$ and $\theta_b=\tau_{b b_0}$ otherwise.
Every positive anchor triangle gives
$\tau_{bj}=\tau_{b b_0}\tau_{j b_0}=\theta_b\theta_j$, so this holds
on all but $o(n^2)$ pairs. For $M'(a,b)=\theta_b M(a,b)$ we obtain
\[
 V(b,j,a)=\ind_{\{M'(a,b)=M'(a,j)\}}
 \qquad\text{on all but }o(n^3)\text{ triples}.
\]
This switch preserves every rectangle product. Together with
$x=1-o(1)$ and $u,y=o(1)$ it proves the claim on all four types.
\end{proof}

\subsection{The endpoint for arbitrary covers}
If a color is sparser than the cover, adjoining a few new vertices
with that color as their link lowers the density. The cost of
quartets with several new vertices is only of second order.

\begin{prop}[Adjoining vertices]\label{p:endpoint}
Let $\tau=t(5,4)$. Suppose $D_n$ covers every five-set on $n$
vertices and has limiting density $d$. Let $L_n$ be a family of
triples meeting every quartet outside $D_n$, in the sense that the
quartet contains a member of $L_n$. If $r$ is the lower limit of the
triple densities, then for every $z>0$,
\begin{equation}\label{eq:adjoin}
 \tau(1+z)^4\le d+4rz+6z^2+4z^3+z^4 .
\end{equation}
In particular $r\ge\tau$ at $d=\tau$. For $D=d-\tau>0$,
\[
 \tau-r\le\sqrt{\frac{3(1-\tau)D}{2}}
 +\frac D6+\frac{D^{3/2}}{24\sqrt{6(1-\tau)}} .
\]
Each conclusion holds separately for each color of an admissible
coloring.
\end{prop}
\begin{proof}
Adjoin $m=\lfloor zn\rfloor$ vertices. Retain $D_n$, join each
triple of $L_n$ to each new vertex, and take all quartets with at
least two new vertices. A five-set with one new vertex is covered
either by its four old vertices or through one of their triples.
The other cases are immediate. The exact number of edges is
\[
 |D_n|+m|L_n|+\binom m2\binom n2+\binom m3 n+\binom m4 .
\]
Divide by $n^4/24$ along a subsequence realizing $r$ and pass to
the limit at fixed $z$. This proves \eqref{eq:adjoin}, or equivalently
\[
 \tau-r\le\frac{D}{4z}+(1-\tau)
 \left(\tfrac32z+z^2+\tfrac14z^3\right).
\]
For $D=0$ let $z\downarrow0$. Otherwise take
$z=\sqrt{D/(6(1-\tau))}$. Either color alone meets every uncovered
quartet, so the argument applies to both.
\end{proof}

If $\tau=5/16$, the square-root order is sharp. For $p=1/2-h$ the
bit rule gives
\[
 f(p)=5/16+3h^2/2+5h^4,\qquad r(p)=5/16-3h/8+O(h^2).
\]
This comparison does not determine the best leading constant.

\begin{cor}[Conditional on Wang]\label{c:wang}
Consider arbitrary five-set covers of limiting density $5/16$
with admissible colorings. Assuming Wang's Theorem~1 \cite{Wang},
the sharp lower limit for either color is $5/16$. Assuming his
Theorem~3, if the designated density also converges to $5/16$,
then $o(n^4)$ cover edits and $o(n^3)$ triple recolorings suffice
to obtain a Giraud cover and its bit rule.
\end{cor}
\begin{proof}
Wang's Theorem~1 gives $\pi(K_5^{(4)})=11/16$, hence $\tau=5/16$.
Apply Proposition~\ref{p:endpoint} and the balanced bit rule.

For stability, Wang's Theorem~3 gives a Giraud cover
$G_n$ with $|D_n\mathbin{\triangle}G_n|=o(n^4)$. Keep the coloring. Every newly
inadmissible quartet belongs to $D_n\setminus G_n$.
To identify the split, put $w=p_nq_n$ for $G_n$. By
\eqref{eq:coverdensity}, with error at most $6/n$ even for small sides,
\[
 o(1)=f(p_n)-5/16+3w^2\rho
 =(\tfrac14-w)\big[\tfrac32+5(\tfrac14-w)\big]+3w^2\rho .
\]
Both terms are nonnegative, forcing first $w\to1/4$ and then
$\rho=o(1)$. Theorem~B$'$ now applies at balance. The choice of
orientation and column signs leaves $G_n$ unchanged.
\end{proof}
We use \cite{Wang}, version 2 of 27 December 2026. We have not
independently replayed Wang's external flag algebra certificate.

\subsection{Changing the internal cover}\label{sec:marks}
Away from balance, it can pay to remove some pure edges and cover
mixed quartets instead. We use collinearity to choose which triples
change their role. We will use this modification again for six and eight.

Give each $A$-vertex an independent uniform point label from an
affine or projective plane with $N$ points and $K$ points per line.
Take independent fair matrix signs, independent of the labels.
Mark a triple of $A$ if its labels are \emph{distinct} and collinear.
We change the cover and the coloring together.

Cover $AAAA$ exactly when zero or four constituent triples
are marked. Cover $AAAB$ exactly when its $AAA$ is marked.
Keep $BBBB$ and the even rectangles, with no $ABBB$ edges.
Designate the unmarked $AAA$ and the equal-row $ABB$.

\begin{lemma}\label{l:mark}
Every uncovered quartet has both colors and every five-set contains
an edge. For side masses $a,b$, the ordered quartet and designated
triple masses are
\begin{align}
 B(a,b)&=a^4+b^4+3a^2b^2+4\eta a^3\big[b-a(1-\xi)\big],
                 \label{eq:marked}\\
 D(a,b)&=a^3(1-\eta)+\tfrac32ab^2,\qquad
 \eta=\frac{(N-1)(K-2)}{N^2},\quad \xi=\frac{2K-3}{2N}.\notag
\end{align}
\end{lemma}
\begin{proof}
An uncovered pure $A$ quartet has both marked and unmarked triples.
In an uncovered $AAAB$ the $AAA$ is unmarked, so the bit-rule
argument still applies. The other mixed types are unchanged. In a five-set with
four $A$-vertices and one $B$-vertex,
a missing pure edge supplies a marked triple. With two or three
$A$-vertices the even rectangle suffices, and four $B$-vertices
give a pure edge.

It remains to consider five $A$-vertices. With at most three labels, four vertices
can be chosen with at most two labels. With four labels, write the
multiset as $x,x,y,z,w$. To avoid a pure edge, $x$ must be collinear
with each pair among $y,z,w$, giving a four-label edge. On five
distinct labels, four on a line suffice. Otherwise there are at most
two marked triples, since two must meet in exactly one point and
a third cannot meet each in at most one point. They lie in at most
four of the five quartets.

\smallskip
\noindent\emph{Counting the changes.}
A specified triple is marked with probability $\eta$. Given a mark,
a fourth point off the line gives exactly one mark, and a repeated
label gives two. Every other choice gives four.
Giving each mark weight one half in the two-mark case, we find that
a pure $A$ quartet is missed with probability
$4\eta((N-K)/N+3/(2N))=4\eta(1-\xi)$. This proves the formulas.
\end{proof}

\term{The Pareto counterexample}
Take $(a,b)=(2/5,3/5)$ and the affine plane $\F_7^2$, so
$(N,K)=(49,7)$. Formula~\eqref{eq:marked} gives
\[
 B=\frac{4915769}{14706125}<0.3351368=f(19/50),\qquad
 D=\frac{16423}{60025}<0.27398=r(19/50).
\]
The same variance argument on disjoint samples gives simultaneous
convergence of both densities, proving the last assertion of
Theorem~B. As Figure~\ref{fig:curve} illustrates, the conditional
endpoint in Corollary~\ref{c:wang} does not extend to the entire
Giraud curve. The unrestricted tradeoff away from balance remains open.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,x=.95cm,y=.95cm]
  \node[font=\small\bfseries] at (3.55,5.14) {Giraud covers};
  \foreach \x/\lab in {0/0.30,2/0.50,4.5/0.75,7/1.00}{
    \draw[guide] (\x,0)--(\x,4.70);
    \node[below] at (\x,-.04) {$\lab$};
  }
  \foreach \y/\lab in {0/0,1.4/0.1,2.8/0.2,4.2/0.3}{
    \draw[guide] (0,\y)--(7.12,\y);
    \node[left] at (-.03,\y) {$\lab$};
  }
  \draw[axis] (0,4.70)--(0,0)--(7.12,0);
  \node[rotate=90] at (-1.03,2.34) {Triple density $r$};
  \node at (3.55,-.81) {Cover density $f$};
  \draw[ink,line width=1.1pt] (7.0000000,0.0000000)
.. controls (6.3333333,0.3500000) and (5.7415625,0.6650000) ..
(5.2128125,0.9493750)
.. controls (4.6840625,1.2337500) and (4.2183333,1.4875000) ..
(3.8050000,1.7150000)
.. controls (3.3916667,1.9425000) and (3.0307292,2.1437500) ..
(2.7128125,2.3231250)
.. controls (2.3948958,2.5025000) and (2.1200000,2.6600000) ..
(1.8800000,2.8000000)
.. controls (1.6400000,2.9400000) and (1.4348958,3.0625000) ..
(1.2578125,3.1718750)
.. controls (1.0807292,3.2812500) and (0.9316667,3.3775000) ..
(0.8050000,3.4650000)
.. controls (0.6783333,3.5525000) and (0.5740625,3.6312500) ..
(0.4878125,3.7056250)
.. controls (0.4360625,3.7502500) and (0.3908240,3.7933000) ..
(0.3513680,3.8357200)
.. controls (0.3250640,3.8640000) and (0.3013333,3.8920000) ..
(0.2800000,3.9200000)
.. controls (0.2266667,3.9900000) and (0.1882292,4.0600000) ..
(0.1628125,4.1343750)
.. controls (0.1373958,4.2087500) and (0.1250000,4.2875000) ..
(0.1250000,4.3750000);
  \fill[ink] (7,0) circle (2pt) (.125,4.375) circle (2pt);
  \node[above left,fill=white] at (7.12,.60) {$p=0$};
  \draw[ink!60,thin] (.21,4.375)--(.85,4.53)--(1.10,4.53);
  \node[right,fill=white] at (1.10,4.53) {Balance $(5/16,5/16)$};
  \filldraw[fill=pine,draw=white] (.351368,3.83572) circle (2.8pt);
  \draw[pine,thin] (.49,3.85)--(1.10,3.85);
  \node[right,text=pine,fill=white] at (1.10,3.85) {$p=19/50$};
  \begin{scope}[shift={(9.07,0)}]
    \node[font=\small\bfseries] at (2.70,5.14) {Detail near $p=19/50$};
    \foreach \x/\lab in {0/0.3340,1.8/0.3345,3.6/0.3350,5.4/0.3355}{
      \draw[guide] (\x,0)--(\x,4.8);
      \node[below] at (\x,-.04) {$\lab$};
    }
    \foreach \y/\lab in {0/0.2734,1.2/0.2737,2.4/0.2740,3.6/0.2743,4.8/0.2746}{
      \draw[guide] (0,\y)--(5.4,\y);
      \node[left] at (-.03,\y) {$\lab$};
    }
    \draw[axis] (0,4.8)--(0,0)--(5.4,0);
    \node at (2.70,-.81) {Cover density $f$};
    \begin{scope}
      \clip (0,0) rectangle (5.4,4.8);
      \draw[ink,line width=1.1pt] (5.8070097,0.8647187)
.. controls (5.2321513,1.3501120) and (4.6606464,1.8352000) ..
(4.0924800,2.3200000)
.. controls (2.5773696,3.6128000) and (1.0859990,4.9035520) ..
(-0.3819112,6.1925837);
    \end{scope}
    \coordinate (G) at (4.09248,2.32);
    \coordinate (A) at (0.96039575,0.81066222);
    \draw[ochre!75,densely dashed] (A) |- (G) |- (A);
    \filldraw[fill=pine,draw=white] (G) circle (3pt);
    \node[above,text=pine,fill=white,inner sep=1pt] at (4.32,2.74) {Giraud};
    \fill[ochre] (A) ++(0,.115)--++(.115,-.115)--++(-.115,-.115)
      --++(-.115,.115)--cycle;
    \node[right,text=ochre,fill=white,inner sep=1.5pt] at (1.17,.48) {Affine plane over $\F_7$};
  \end{scope}
\end{tikzpicture}
\caption{The Giraud tradeoff for $0\le p\le1/2$. At left the marker
for $p=19/50$ would also hide the affine point. The enlargement at right
shows the affine construction strictly below and to the left of
$(0.3351368,0.27398)$. The dashed rectangle records the two savings.}
\label{fig:curve}
\end{figure}

\term{Link costs}
Sending a triple to a target means covering it with every vertex
in that target. For $w=a+b$ and target masses $c_0,c_1$, send
designated triples to the second target, all others to the first.
Write
\begin{equation}\label{eq:paircost}
 P_s(a,b;c_0,c_1)=B(a,b)+4\big[c_0w^3+(c_1-c_0)D(a,b)\big].
\end{equation}
From now on $s$ denotes the order of a \emph{projective} plane over
$\F_s$, with $N=s^2+s+1$, $K=s+1$, or $s=0$ for no marks
($\eta=\xi=0$). The positive orders used below are prime.
A complete block has all internal edges and sends all triples to one
target of mass $c$, costing $w^4+4cw^3$. In either block, an independent
set of $n\ge2$ vertices uses at least $n-2$ distinct triple colors.

\section{Biased links for six vertices}\label{sec:six}
We return to the eight affine roots. A triple in one root can force
an entire plane of other roots to be empty. The first construction
sends the rarer color to the heavier of two planes. A third destination
gives a further saving, provided that every extra vertex in the
repeated root forces a new color.

In both constructions we cover every plane transversal and every
double pair (two vertices in each of two different roots).
An independent set therefore occupies at most four roots, at most
one of them repeated.

\term{Two destinations}
The bit rule alone brings the cost below $0.154$.
In root order $0,\ldots,7$ take raw masses
\[
 w=(17,17,17,16,15,15,12,12),\qquad \sum_i w_i=121 .
\]
Within root $i$ use a balanced Giraud block with independent fair
signs. For its destinations choose the two lightest distinct planes avoiding
$i$, breaking
ties lexicographically. Send the designated fraction $5/16$ of triples
to the heavier plane and the rest to the lighter. The raw target
masses $(a_i,b_i)$ are $(54,57),(54,58),(57,58),(60,60)$, each
twice consecutively.

To check capacity, suppose a root repeats. It contains at most four
vertices. If it contains three, one plane must be empty. The support
then lies in the complementary plane, of which at most three roots
can be occupied. Four vertices force both planes to be empty. Since
both planes avoid $i$, they meet in two points, leaving at most two
roots. In every case the capacity is five.

Plane transversals and double pairs cost $26339988$ in raw units.
Including blocks and links gives
\[
 \frac{26339988+\sum_i\big[5w_i^4/16+
 4w_i^3(a_i+5(b_i-a_i)/16)\big]}{121^4}
 =\frac{528167993}{3429742096}<0.154 .
\]
This improves the reweighted comparison in Section~1.

\term{Three destinations}
For the stronger bound return to masses $w_i$ summing to one.
Within root $i$ use three triple colors $0,1,2$, sending each to its
own plane of other roots. With the extra color we can afford five vertices in
one root, provided that the presence of all three colors leaves
no other root available.

We chose the planes in
Appendix~\ref{app:six} so that each new color reduces the possible
support by one. Avoiding one leaves
only its complementary plane, hence at most three independent roots.
Avoiding two leaves two roots, and avoiding all three leaves only $i$.

This reduces the construction to a local requirement within each root.
\begin{equation}\label{eq:triple}
 \text{every independent set of size $n\ge2$ uses at least $n-2$
 distinct triple colors.}
\end{equation}
Indeed, at most one root repeats. If it contains $n\ge2$ vertices,
then \eqref{eq:triple} forces the support down to at most $4-(n-2)$
roots. Adding the extra $n-1$ vertices gives at most five vertices
in all. In particular, six vertices in a single root must be excluded
locally, since they would require a fourth color.

\subsection{The three-color rule}
We use two smaller blocks to supply the colors on pure triples.
The mixed triples must coordinate these colors across the blocks.

Split a root into $A,B$ of masses $\alpha,\beta$. On $A$ use the block
of Lemma~\ref{l:mark} with colors $(1,2)$ in that order. There are
two options for $B$. In the \emph{complete} option use a complete
block of color 0. In the \emph{split} option use the block of
Lemma~\ref{l:mark} with colors $(0,2)$. Give every $AAB$ color 0.
For $ABB$ take a new array of independent bits on $A\times B$.
Unequal entries in its row give color 0. For equal entries use the
following rule.
\begin{itemize}
\item In the complete option take fair bits and independent row flags
in $\{1,2\}$, assigning the flag of the row.
\item In the split option take probability $1/2-z$ of bit zero.
Give the $B$-vertices independent fair binary tags, independent of
the array. Assign 2 when the two bits are zero and the tags differ,
and 1 otherwise.
\end{itemize}
The only new internal edges are rectangles in which the two $ABB$
triples on the common $B$-pair have the same color. All random choices
at different stages use fresh randomness.

\begin{lemma}
Both options satisfy \eqref{eq:triple}.
\end{lemma}
\begin{proof}
The pure cases follow from the block rules. For a mixed set let $x,y>0$ be the
occupancies of $A,B$ in an independent set. Each is at most four.

\smallskip
\noindent\emph{One side is a singleton.}
For $y=1$ the $A$ colors exclude 0 and an $AAB$ supplies it if
$x\ge2$. For $x=1$ and $y=2$ one color suffices. If $x=1$ and $y\ge3$, the row
has an equal-bit pair.
In the complete option this supplies a nonzero color in addition to
the pure color 0, and $y=3$. In the split option, either there is
a pair of color 1 or all equal pairs have color 2. In the former
case 1 is new. In the latter, the zero bits must have distinct tags,
so there are at most two of them. There is at most one bit equal to
one, since two would give color 1. Thus $y=3$ and the row uses 0 and 2.

\smallskip
\noindent\emph{Parity on a triangle.}
Now let $x,y\ge2$. The rectangle rule makes the $x$ row colors on
each $B$-pair distinct, so $x\le3$. These colors already suffice
when $y=2$. For $y\ge3$, three rows would
give exactly one zero on each pair of a $B$-triangle. This is impossible,
since a binary row has an even number of unequal pairs on a
triangle, whereas the proposed total is odd. With two rows, color 0
is present from $AAB$. If a nonzero color were absent, each pair
would again have exactly one zero, giving the same contradiction.
Thus all three colors occur.

\smallskip
\noindent\emph{Excluding two rows on four columns.}
For $y=4$ we must also exclude two rows, since three colors would
no longer suffice. Only the split option is possible, and by the
singleton argument each row contains a color-1 pair. Consider the
cut of each row into its zero and one classes. Every pair crossing
the first cut has equal bits in the other row, since it cannot have
color 0 twice. If the first cut is nontrivial, its crossing pairs
form a connected graph. Thus at least one row is constant.

A constant row of ones would force the other row to avoid 1, which
is impossible on four vertices. A constant
row of zeros gives 1 on equal tags and 2 on unequal tags. In the other
row an equal-bit pair must therefore have unequal tags and two one
bits. This allows at most two ones and one zero, again impossible.
\end{proof}

\subsection{Cost}
Write $c_0\le c_1\le c_2$ for the target masses in the listed order.
In the complete option the probability of flag 1 is
$\min(1,1/2+(c_2-c_1)/\alpha)$, with the rest on flag 2.
Let $u_j$ be the row-color probabilities on a fixed $B$-pair conditional
on its tags. In the complete option these are $(1/2,\theta/2,(1-\theta)/2)$
for flag probability $\theta$. In the split option, with $v=1/2-z$,
\[
 u_0=2v(1-v),\qquad u_2=v^2\ind_{\{\text{different tags}\}},
 \qquad u_1=1-u_0-u_2 .
\]
Conditional on these tags the rows are independent, so the probability
of a color match is the sum of the squared conditional probabilities.
Including outgoing triples, the mixed cost is
\begin{equation}\label{eq:mix}
 6\alpha^2\beta^2\E\sum_{j=0}^2 u_j^2+
 12\left(\alpha^2\beta c_0+\alpha\beta^2\E\sum_{j=0}^2 c_j u_j\right).
\end{equation}
In particular, the square must be taken before averaging over tags.
Within each root add the two pure block costs from
Section~\ref{sec:marks}. The plane transversals and double pairs
contribute a further
\begin{equation}\label{eq:base}
 24E(w)+6\sum_{i<j}w_i^2w_j^2.
\end{equation}
The multiplicities in the roots and their children distinguish all
these edge patterns, so the costs add without overlap.
The data of Appendix~\ref{app:six} give an ordered cost below
$0.153899873698$. Restricting the positive marking orders to $5,11,23$
as specified there gives a separate bound below $0.153899875587$.

For comparison, the reweighting of Example 3.4 in Section~1 follows
by adding to \eqref{eq:base} the sum of
$5w_i^4/16+2w_i^3(c_0+c_1)$ for the two planes of that example.
The two colors there are the parities of first-side occupancy in a
balanced Giraud block.

\section{Circular words for seven and beyond}\label{sec:words}
Here an excess in one layer forces a deficit in the next. Arranging
the layers in a circle makes these changes cancel, leaving a local
covering problem on one column and four labels. We first explain
how to repair the earlier rule at unchanged cost. We then use more
of the information in the first differing digits to reduce the
number of internal edges.

\subsection{Layers and labels}
Use $m\ge2$ equal layers in cyclic order, each with four equal columns
indexed by $D=\F_2^2=\{0,1,2,3\}$. Write $\oplus$ for binary addition
and $D^*=D\setminus\{0\}$. Cover every transversal of the four columns
of one layer and every double pair in distinct columns of that layer.
Give each vertex an independent infinite word of uniform digits in
$D$. Within a column the words are almost surely distinct.

For each column form an auxiliary system consisting of its words and
the four column labels of the next layer. Each label stands for any
vertex of the corresponding column, and an edge using several labels
requires them to be distinct. The
\emph{depth} of a word pair is the first position at which they differ,
starting at zero, and its color is the sum of their digits there.
Two labels likewise have their sum as color. We cover two words
and two labels when the two pairs have the same color. Four labels
are already covered by the transversal rule.
It remains to give the rules for a word triple and one label, and
for four words.

\begin{lemma}\label{l:circle}
If each auxiliary system of one column and four labels has capacity
four, the circular system has capacity $3m$.
\end{lemma}
\begin{proof}
Let $b_i$ be the number of occupied columns and $g_i$ the largest
column occupancy in layer $i$ of an independent set. The within-layer edges
give $b_i\le3$ and allow at most one
column to repeat. Applying the local hypothesis to a largest column
gives $g_i+b_{i+1}\le4$. Thus the size in layer $i$ is
\[
 b_i+g_i-\ind_{\{b_i>0\}}\le3+b_i-b_{i+1},
\]
also for an empty layer. Summing around the cycle cancels the two
column counts and gives the assertion.
\end{proof}

\subsection{The triple rule in the arXiv version}
A word triple is \emph{rainbow} if its three pair depths coincide.
Its pair colors then run through $D^*$. Otherwise two pairs have
the same shallow depth and color $j$, and the unique deeper pair has
color $c$ and common initial digit $a$. Call the remaining word the
apex. Write $L_c(a)=\{a,a\oplus c\}$.

We refer here specifically to Proposition~6.1 of Sidorenko's
\arxiv{2009.12955v2} \cite{S21}, pp.~9--10. Our observation concerns
that version only. The two halves of the digit set are
$\{0,1\}$ and $\{2,3\}$. A word quartet is covered if its first-half
occupancy is even. Rainbow triples have no destinations. The printed
definition sends a nonrainbow triple to $L_c(a)$ when the apex starts
in the same half as $a$, and to its complement otherwise. The proof
in the rainbow case uses the opposite choice.

Here is a seven-set missed by the printed rule. Use two layers, only
column 0 in each, and the following words of length two.
\[
 \begin{array}{c|cccc}
 \text{layer }0&00&01&02&20\\
 \text{layer }1&00&01&02&
 \end{array}
\]
There is no pair of different target labels. The quartet in layer 0
has odd first-half occupancy. Both copies of $00,01,02$ are rainbow.
Each remaining triple in layer 0 has apex $20$ and is sent to the
complement of a line through 0. Thus none of the 35 quartets is an
edge. Reversing the choice covers nine of them.

To check that the reversal repairs the construction, consider
how many labels a local five-set contains. Four labels give a
transversal, and three labels exhibit every pair color. If the difference of
two labels misses all pair colors of a word triple, it differs from
$c$. The labels then meet both lines of direction $c$.

It remains to check four words and one label, then five words. For odd first-half
occupancy consider the triple in the majority half. If it is
nonrainbow, its line and the line of the triple formed by its
deeper pair and the outsider are complementary. If rainbow, its three
initial digits coincide, since a half contains only two digits.
Its three pairs together with the outsider now give all three lines
through that digit. Finally five words always contain a quartet of
even occupancy. This proves capacity four locally. Lemma~\ref{l:circle}
gives the required upper bound $3m$ on independence, correcting also
the printed $3m+1$ in the proof. The reversal preserves the count.

\subsection{A new triple rule}
The new rule lets a triple control two different types of quartet.
Attach to a triple $T$ two sets $U(T)\subseteq D$ and
$V(T)\subseteq D^*$. The first gives the target labels, the second
the exterior differences allowed for a $3+1$ quartet of words.
For a rainbow triple both sets are empty. Otherwise use the notation
$a,c,j$ above. Write $\overline L$ for the complement in $D$.
For $c\ne j$ let $v$ be the member of $\{c,j\}$ that succeeds the other
in the cycle $1,2,3,1$.
\[
\begin{array}{@{}lll@{}}
\toprule
\text{Triple type} & U(T)& V(T)\\
\midrule
\text{Two initial digits},\ c=j & L_c(a)&\varnothing\\
\text{Two initial digits},\ c\ne j & \overline{L_c(a)}&\varnothing\\
\text{One initial digit},\ c=j & \overline{L_c(a)}& D^*\setminus\{c\}\\
\text{One initial digit},\ c\ne j & L_v(a)&\{v\}\\
\bottomrule
\end{array}
\]
Cover a word triple with each label in $U(T)$. For a quartet use
its initial-digit multiplicities as follows.
\begin{itemize}
\item $1+1+1+1$. Cover every such quartet.
\item $2+1+1$. For the pair in digit $a$ of color $c$, cover if
$a\oplus c$ is absent.
\item $2+2$. For digits $a,b$, cover unless the two pair colors
are equal to some $c\ne a\oplus b$.
\item $3+1$. For triple $T$ in $a$ and singleton in $b$, cover if
$a\oplus b\in V(T)$.
\item $4$. Cover unless the four subtriples together have
$\bigcup U(T)=D$ and $\bigcup V(T)=D^*$.
\end{itemize}
Each rule is invariant under permutation of the words. In particular
the shallow color of a nonrainbow triple is unambiguous. There is no
comparison of absolute depths in different branches.

\begin{lemma}\label{l:word}
The new auxiliary system has capacity four. The probability of a word
edge on four independent words is $757/1680$.
\end{lemma}
\begin{proof}
A single finite recursion proves both assertions. The first step
is to compress the prefix tree. We must keep the
initial digit even when all words agree there. Below this first step suppress
every unary node of the prefix tree and stop at singletons. This
preserves every initial digit and the color of every pair. On any
triple the order of its two branching levels, or their coincidence,
is preserved because its branch points are comparable. Thus all rules,
including those on subquartets of five words, survive compression.

\smallskip
\noindent\emph{Enumerating shapes with their probabilities.}
To generate the shapes with $n$ leaves, run through the weak compositions
$n_0+\cdots+n_3=n$ in digit order. Below the first step omit compositions
with just one positive part when $n\ge2$. For each composition take the
Cartesian product of the four recursively generated lists, prefixing
digit $i$ to the words of child $i$. Below the first step sizes zero
and one have a single shape, respectively the empty collection and
one empty word. The probability multiplier at a branching step is
\[
 \frac{n!}{\prod_i n_i!}\,
 \begin{cases}
  1/4^n&\text{at the initial digit},\\
  1/(4^n-4)&\text{below it}.
 \end{cases}
\]
The second line conditions on a nonconstant digit. Multiply the factors
along the recursion. This counts unordered shapes with their full
sampling probabilities.

\smallskip
\noindent\emph{Checking capacity.}
For a shape $S$ of size $n=2,3,4$, form $U_S$ as the union of its
triple targets and $C_S$ as its set of pair colors. For each
$J\in\binom D{5-n}$ test the disjunction
\[
 \bigl[n=4\text{ and }S\text{ is covered}\bigr]\quad\text{or}\quad
 U_S\cap J\ne\varnothing\quad\text{or}\quad
 (\exists\{i,j\}\in\tbinom J2)\ i\oplus j\in C_S .
\]
The three alternatives correspond to an edge on words alone, a
triple sent to a label, and two pairs of matching color. For one
word the four labels suffice. At size five, test whether
any of the five four-subsets satisfies the word rule. The complete
counts are
\[
\begin{array}{@{}lrrrrr@{}}
\toprule
 n&1&2&3&4&5\\
\midrule
 \text{Shapes}&4&30&380&6\,005&106\,260\\
 \text{Tests}&4&120&2\,280&24\,020&106\,260\\
 \text{Failures}&0&0&0&0&0\\
\bottomrule
\end{array}
\]
As a check on the $3+2$ case, missing all three $2+2$ edges forces
every pair of the majority triple to have the minority color $c$
different from the exterior difference. The third row of the triple
table then covers a $3+1$.

\smallskip
\noindent\emph{Computing the density.}
At $n=4$, sum the products of the probability multipliers over
the covered shapes. In the order of the five quartet rules above
the contributions are
\[
 \frac3{32}+\frac3{16}+\frac7{64}+\frac1{20}+\frac{67}{6720}
 =\frac{757}{1680}.\qedhere
\]
\end{proof}

\term{Circular cost}
Conditioning on the first nonconstant digit gives rainbow probability
$24/(64-4)=2/5$. Since each nonrainbow triple has two targets and
a rainbow triple has none, the expected number of targets is $6/5$. A word pair
matches four ordered label
pairs. In units of one column's fourth power, the layer transversal
and double pairs cost 24 and 36. There are four source columns
and respectively $1,4,6$ choices of positions for the labels in the
remaining three rules. Even for $m=2$ the opposite pair rules are
disjoint, since the source pair is in one column and the target pair
in two. Lemmas~\ref{l:circle} and \ref{l:word} now give
\[
 t(3m+1,4)\le
 \frac{24+36+4(757/1680)+16(6/5)+24\cdot4}{256m^3}
 =\frac{74341}{107520m^3}.
\]
Replacing $757/1680$ by $1/2$ recovers $443/(640m^3)$ for the corrected
earlier rule. At $m=2$ the new value is $74341/860160$.
For $m\ge3$ combining different capacities will give a stronger
bound (Section~\ref{sec:combine}).

\section{Pair colors for eight through twelve}\label{sec:pairs}
We can share a constraint without building a tree. Give pairs in
different groups access to a common set of colors, and forbid an
independent set to use the same color in two groups. A monochromatic
triangle may force a further loss by making an outside group empty.
The point of the construction is to count these losses without
charging twice for the same empty group.

\subsection{Counting colors and empty targets}
Each group colors its internal pairs. Between different groups
cover every double pair of the same color. For a group let $n$ be
its occupancy, $V$ the set of pair colors used and $T$ the set of
targets charged by its triples. Each charged target is empty in an
independent set. We arrange that
\begin{equation}\label{eq:group}
 n\le\ind_{\{n>0\}}+|V|+|T|.
\end{equation}
We require a specified pair color for each target charge. Two parts
that cannot share this color cannot both charge the same target.
Hence each charge can be offset against a distinct empty place.
If the groups have $g$ available places and $d$ colors in total,
summing \eqref{eq:group} then gives capacity $g+d$.

\term{Joining parts}
For two disjoint parts let $Z,Z'$ be their vectors of \emph{ordered}
pair masses by color, with zero entries for unused colors. Covering
same-color double pairs costs $6Z\cdot Z'$. A binary join of two
parts of masses $x,y$ adds these edges and gives all crossing pairs
a fresh color $h$. Its vector is $Z+Z'+2xy\,\mathbf e_h$.
If the target charges of the children cannot coincide, the join
preserves \eqref{eq:group}. Indeed, when both children are occupied,
the fresh color accounts for the second nonempty child. At the top, different
groups need no color on pairs
between them.

\term{Polygons}
Divide a part into four or five equal cells. Pairs in one cell have
color $r$. On four cells numbered from zero, use $h$ across the
halves $\{0,1\},\{2,3\}$ and $l$ within halves between cells.
On five cells use $h$ on a five-cycle and $l$ on its complement.
The three colors are distinct. Cover all four-cell transversals
and all double pairs in different cells, irrespective of color.
Inside a cell use either a complete block or a two-color block
from Section~\ref{sec:marks}, with targets outside the group.

An independent set occupies at most three cells, only one of which
can repeat. Three distinct cells use both intercell colors, since
neither color contains a triangle. The first repetition supplies $r$ and each vertex
beyond two in that cell costs a distinct target. This proves
\eqref{eq:group}. For cell mass $x$ and $j$ cells, the cost before
internal blocks and links is
\[
 \left(24\binom j4+6\binom j2\right)x^4 .
\]
The vector in order $(r,h,l)$ is $x^2(4,8,4)$ or $x^2(5,10,10)$,
respectively.

\term{Randomly colored pairs}
Use two colors with respective targets. Cover a quartet if all its
pairs have one color or if it has no monochromatic triangle. Send
each monochromatic triangle to the target of its color.
Assume the two targets are distinct.

To prove the counting inequality, consider an independent set and
apply the elimination argument for threshold graphs. The red
neighborhoods of $u,v$ outside $\{u,v\}$ are nested. Otherwise we
would have $ux,vy$ red and $uy,vx$ blue, giving a quartet without
a monochromatic triangle. Choose $v$ of maximum red degree. If a
blue neighbor $w$ had a red neighbor $x$, nesting the neighborhoods
of $x$ and $v$ and using maximality would put $w$ in the red
neighborhood of $v$.

Thus we can delete a vertex whose pairs to all remaining vertices
have one color. Delete $v$ if it is red to all, and otherwise delete
$w$, which is blue to all. Repeat down to one vertex, recording the
color at each step. Every pair takes its earlier endpoint's color.
Three occurrences of one color give a monochromatic quartet with
the last vertex. Two occurrences give a monochromatic triangle with
it, and every such triangle starts with two equal colors. The first
occurrence therefore contributes a pair color and the second a
target. Hence $n-1=|V|+|T|\le4$ for $n\ge1$, proving
\eqref{eq:group} and $n\le5$.

As a check, assign all bit strings to the pairs in lexicographic
order and reject those containing a covered quartet. The counts are
\[
\begin{array}{@{}lrrrrr@{}}
\toprule
 n&2&3&4&5&6\\
\midrule
 \text{Strings}&2&8&64&1024&32768\\
 \text{Survivors}&2&8&44&200&0\\
 \min (|V|+|T|)\text{ among survivors}&1&2&3&4&\text{--}\\
\bottomrule
\end{array}
\]
These counts are independent of the distribution used to color pairs.

The capacity argument leaves us free to choose the distribution
that determines the cost. Give vertices independent fair signs
$\epsilon_i$. Conditional on them,
pairs independently have the first color with probability
$p+z\epsilon_i\epsilon_j$, where $0\le p\pm z\le1$. Write $q=1-p$.
The pair vector for mass $x$ is $x^2(p,q)$ and the cost with target
masses $u,v$ is
\begin{align}
 G(x;p,z;u,v)&=x^4 J(p,z)+4x^3\big[(p^3+z^3)u+(q^3-z^3)v\big],
 \label{eq:graph}\\
 J(p,z)&=p^6+q^6+3p^4q^2+3q^4p^2+12p^3q^3\notag\\
 &\quad+\big[12(p^2-q^2)-8(p^3-q^3)\big]z^3+12pqz^4.\notag
\end{align}
Indeed the two triangle probabilities follow by expansion, since a
term with a sign to an odd power averages to zero. For the quartets,
the possible first-color graphs are the empty and complete graphs,
three matchings of size two and their complements, and twelve paths
on four vertices. To obtain $J$, for each graph multiply
$p+z\epsilon_i\epsilon_j$ over edges and $q-z\epsilon_i\epsilon_j$
over nonedges and average over the sixteen sign vectors. Only the
constant term, triangles and four-cycles survive this average.

\subsection{Two bounds for eight}
A simple example shows how to coordinate the targets. Take four
equal four-cell groups, with complete cells.
In group order $0,1,2,3$ take
\[
 (h_i)=(0,0,1,2),\quad (r_i)=(1,2,2,1),\quad
 (\text{target}_i)=(1,0,0,1),
\]
with $l_i$ the remaining color in $\{0,1,2\}$. Each target has a
fixed repeat color, so the capacity is $4+3=7$. A pair of groups
has conditional color-match probability $6/16$ for groups 0 and 1
and $5/16$ otherwise. The elementary bound is therefore
\[
 t(8,4)\le4\left[\frac{64}{16^4}+\frac{4\cdot4}{16^3\cdot4}\right]
      +\frac6{4^4}\frac{6+5\cdot5}{16}=\frac{109}{2048}.
\]

For the stronger bound we retain four groups but replace two of
them by joins and use pentagons in the other two. Take masses
\[
 (a,b,c,d)=(252253,257657,245441,244649)/10^6.
\]
Groups 0 and 1 are joins of two equal randomly colored parts, the
join color being the group index. Both children use the parameters
in the same row.
\[
\begin{array}{@{}ccccc@{}}
\toprule
 \text{Group}&\text{Pair colors}&\text{Targets}&p&z\\
\midrule
 0&(1,2)&(2,3)&474/1000&72/1000\\
 1&(0,2)&(0,3)&478/1000&0\\
\bottomrule
\end{array}
\]
Group 2 is a pentagon with $(r,h,l)=(0,1,2)$, targets $(0,1)$
and order-53 projective markings in each cell, with first-side
proportion $453/1000$. Group 3 is a pentagon with $(r,h,l)=(1,0,2)$
and complete cells targeting group 2.

\term{Checking the charges}
Charges to targets $0,1,2,3$ require colors $0,0,1,2$, respectively.
Each polygon has at most one repeating cell. Within a randomly
colored part we charge each triangle color just once. Across parts
competing for one target the common required color forces a double
pair, including between the children of a join. The charges thus
count distinct empty groups, proving capacity seven.

\term{Evaluating the cost}
Put $p=474/1000$, $p'=478/1000$, $x=c/5$, $y=d/5$, $\gamma=453/1000$.
For a joined group of mass $w$ set
\[
 J_2(w;p,z;u,v)=2G(w/2;p,z;u,v)+6(w/2)^4(p^2+(1-p)^2).
\]
The four group costs including links are
\begin{align*}
 &J_2(a;p,72/1000;c,d),\qquad J_2(b;p',0;a,d),\\
 &180x^4+5P_{53}(\gamma x,(1-\gamma)x;a,b),\qquad
 185y^4+20cy^3 .
\end{align*}
Add $6\sum_{i<j} Z_i\cdot Z_j$ for the four vectors in color order
$0,1,2$,
\[
 \frac{a^2}2(1,p,1-p),\quad \frac{b^2}2(p',1,1-p'),\quad
 \frac{c^2}5(1,2,2),\quad \frac{d^2}5(2,1,2).
\]
The result is below $0.052522499400$. Replacing $P_{53}$ by $P_0$
at these weights gives a cost between $0.052522500924$ and
$0.052522500925$, so the markings affect the stated bound.

\subsection{Pentagons for ten}
For ten, all pair colors can be chosen deterministically. We use
five groups with respective masses
$(19794,20638,20104,20104,19360)/10^5$. Each group is a binary
join of two equal pentagons. The pair palette is $\{0,1,2,3\}$.
For each child we give its repeat color and target as $(r,T)$.
Use the other two colors besides the join color and $r$ on the
cycle and its complement in increasing order. All cells are complete.
\[
\begin{array}{@{}cccc@{}}
\toprule
 \text{Group}&\text{Join color}&\text{First child}&\text{Second child}\\
\midrule
 0&0&(2,2)&(3,3)\\
 i=1,2,3&i&(0,4)&(0,4)\\
 4&0&(1,0)&(1,0)\\
\bottomrule
\end{array}
\]
Repeat colors $0,1,2,3$ charge groups $4,0,2,3$ respectively.
The same disjointness argument gives capacity $5+4=9$.
For a child of cell mass $x$ targeting mass $u$, use
$185x^4+20ux^3$. Adding the join and group collision costs gives
$147140764924706820853/6250000000000000000000<0.023542522388$.

\subsection{Two pair colors on affine roots}\label{sec:expansion}
For $k=9,11,12$ take affine seeds and possibly isolated roots.
Use all plane transversals. Each root colors its pairs with $0,1$,
and equal-color double pairs between roots are edges. In addition
to \eqref{eq:graph} with $z=0$, use the following deterministic
root. Split it into equal halves, giving within-half pairs color $i$
and crossing pairs color $1-i$. Cover four vertices in a half and
all double pairs between halves. Send triples in a half to the
target of color $i$.
The occupancies are at most three per half with at most one half
repeating, so \eqref{eq:group} holds. For mass $x$ and target mass $u$
this costs $x^4/2+x^3u$ and gives vector $(x^2/2,x^2/2)$.

The data below use raw weights divided by their sum. Number seeds
from zero, and positions within each seed from zero to seven.
A target in a seed means a least-weight plane of that seed avoiding
the source root, breaking ties lexicographically.
\begin{itemize}
\item For nine, use one seed with weights $1000$ and two isolated
roots of weights $2413$ each. Color $j$ targets isolated root $j$.
Use the random rule with $p=1/2$ on the seed and the deterministic
rule with $i=1-j$ on isolated root $j$.
\item For eleven, use two seeds, each of weights
\[
 (9142,8925,8783,8783,11186,11186,10910,11085).
\]
Color $j$ targets seed $j$. Use the random rule. In seed 0 take
$p$ equal to $485/1000$ on positions 0 and 1, $484/1000$ on
2 and 3, and $1/2$ elsewhere. In seed 1 use $1-p$ at each position.
\item For twelve, use two seeds each of weights
$(951,951,951,951,1049,1049,1049,1049)$ and one isolated root
of weight $2215$. The seeds use the deterministic rule with $i=0$
targeting the isolated root. That root uses the random rule with
$p=1/2$, color $j$ targeting seed $j$.
\end{itemize}
To check the three constructions together, observe that the initial
bounds on the number of occupied roots are respectively
$6,8,9$. Each empty plane reduces its seed budget by one since the
complement is a plane. Each charged singleton also costs one.
In the first two constructions the two colors charge different
budgets and no color can be used by two roots.

For twelve the
singleton and the affine roots cannot both charge color 0. The only
other possible charge is from the singleton to seed 1, distinct
from its color-0 target. Thus each charge costs a separate support
unit. Summing \eqref{eq:group} leaves at most two additional vertices
for pair colors, as required. For the density add the root costs,
$24E(w)$ for each seed using its normalized weights, and
$6\sum_{i<j}Z_i\cdot Z_j$ over all roots. These give the corresponding
rows of Table~\ref{tab:finite}.

\section{Finite trees and bounds for all larger orders}\label{sec:finite}
At a fixed clique order we have too few slots to keep splitting
until repetitions become negligible. We stop the trees early and
use the last slot to detect a repeated leaf. Triple links then
account for further repetitions. Finally, taking disjoint unions
turns a short table of finite constructions into bounds valid at
every sufficiently large order.

\subsection{Tree slots for thirteen through twenty-five}
Take $m$ affine seeds with unit roots and $s$ isolated roots of
mass $w$. Set $b=k-1-4m-s$ and $d=b-1$. Halve each root for $d$
levels. Here the leaves themselves are \emph{terminals}, and a
terminal counts as active if at least two vertices occupy it.
As before cover plane transversals. Use slots $0,\ldots,d-1$
for branching nodes and slot $d$ for all terminals. At a branching
node a pair uses the two children. At a terminal any pair qualifies.
Cover all collisions of pairs from distinct nodes in the same slot.

\term{Assigning levels}
Process the affine roots first, then the isolated ones. For each root
sort the first $d$ slots by increasing current pair load, breaking ties
by index, before adding any of this root's nodes. Put the entire level
$j$ in position $j$ of this order, starting at zero. If the root has
mass $x$, each of the $2^j$ nodes at depth $j$ adds unordered pair mass
\[
 z_j(x)=
 \begin{cases}
 x^2/4^{j+1},&0\le j<d,\\
 x^2/(2\cdot4^d),&j=d .
 \end{cases}
\]
The factor $1/2$ for terminals converts ordered pairs in a single
part to unordered mass.

\term{Choosing targets}
For each terminal count the isolated roots other than its own.
If there is one, use a complete terminal and target that root.
If there are two, use a balanced Giraud cover and send triples to
these two roots according to the parity of their first-side occupancy.
If there are none, use the same parity rule with two nonparallel
coordinate planes in one affine seed as targets, both avoiding the
source root. For example, in its
own seed take the two sets obtained by flipping the prescribed value
of bit 0 or bit 1 of the source label, leaving the other bits free.
For an isolated source use label 0 in the first seed as the reference.

\term{Counting repetitions}
An independent set activates at most one node per slot. In particular,
only one terminal can repeat. Within that terminal each vertex beyond
two costs one support unit. A triple forces an empty target, and an
uncovered Giraud quartet forces both targets empty because deleting
a vertex from one side or the other gives triples of opposite parities. Empty
isolated roots
cost one each, and the complement of either target plane is a plane,
while the complement of both together has size two. Thus
\eqref{eq:count}, with a unit for the first terminal repetition and
the target losses for further repetitions, gives capacity
$4m+s+b=k-1$.

\term{The finite cost}
Let $L_i$ be the final slot loads, and $z_u$ the node contributions.
For a root of mass $x$ let $f_x=1$ or $5/16$ according as its terminals
are complete or Giraud, and let $y_x$ be the mass of one target
($w$ or 4). Both targets have equal mass when two are used. The
ordered bound divided by the fourth power of total mass is
\begin{equation}\label{eq:finite}
 \frac{336m+12\big(\sum_i L_i^2-\sum_u z_u^2\big)
       +\sum_{\rm roots}\big(f_x x^4/8^d+4y_x x^3/4^d\big)}
 {(8m+sw)^4}.
\end{equation}
Indeed each terminal costs $f_x(x/2^d)^4+4y_x(x/2^d)^3$ beyond
collisions. The parameters in Appendix~\ref{app:finite} give the
last thirteen rows of Table~\ref{tab:finite}.

\subsection{Combining capacities}\label{sec:combine}
Figure~\ref{fig:finite} compares the finite bounds on a common scale.
A few individual bounds already fall below the horizontal line at
$2/3$. To turn these isolated gains into a uniform bound we need
a way of filling the gaps between capacities.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,x=.69cm,y=32cm]
  \foreach \y in {.64,.68,.72,.76,.80}{
    \draw[guide] (5.5,\y)--(25.5,\y);
    \node[left] at (5.45,\y) {$0\y$};
  }
  \foreach \k in {6,...,25}{
    \draw[axis] (\k,.630)--(\k,.6278);
    \node[below] at (\k,.627) {$\k$};
  }
  \draw[axis] (5.5,.814)--(5.5,.630)--(25.5,.630);
  \node[rotate=90] at (3.35,.722) {Upper bound on $t_*(k,4)$};
  \node at (15.5,.602) {Clique order $k$};
  \draw[pine,dashed] (5.5,{2/3})--(25.5,{2/3});
  \node[above right,text=pine,fill=white,inner sep=1.5pt] at (5.7,.669) {$2/3$};
  \draw[ink!70,densely dotted,line width=.85pt]
    (5.5,.637276047)--(25.5,.637276047);
  \node[above right,fill=white,inner sep=1.5pt] at (5.7,.6405) {$t_*(4)<0.637276047$};
  \draw[ink,line width=.85pt] plot[mark=*,mark size=1.78pt,
    mark options={draw=ink,fill=ink}] coordinates {
    (6,0.801561843) (7,0.777842495) (8,0.750634054) (9,0.728945710)
    (10,0.715104118) (11,0.698255613) (12,0.685587230) (13,0.697207584)
    (14,0.683768729) (15,0.669211117) (16,0.680178404) (17,0.668068367)
    (18,0.672615275) (19,0.688456073) (20,0.655121733) (21,0.664024749)
    (22,0.677732616) (23,0.679358835) (24,0.660346957) (25,0.665010572)};
  \foreach \k/\bound in {
    6/0.802611,
    7/0.778711,
    8/0.765046,
    10/0.729885,
    14/0.725684,
    17/0.722438,
    20/0.715601,
    23/0.714739}{
    \draw[ochre,line width=.9pt] (\k,\bound) ++(-3.35pt,-3.35pt)
      rectangle ++(6.7pt,6.7pt);
  }
  \draw[ink,line width=.85pt] (16,.796)--(17,.796);
  \fill[ink] (16.5,.796) circle (1.78pt);
  \node[right,fill=white] at (17.22,.796) {This paper (Table~\ref{tab:finite})};
  \draw[ochre,line width=.9pt] (16.5,.778) ++(-3.35pt,-3.35pt)
    rectangle ++(6.7pt,6.7pt);
  \node[right] at (17.22,.778) {Sidorenko (2021, Section~9)};
\end{tikzpicture}
\caption{Finite upper bounds from Table~\ref{tab:finite}. Squares
mark the eight printed values in \cite[Section~9]{S21}. At $k=6,7$
the dots lie just below the centers of the squares. The dotted line
marks the asymptotic ceiling from Theorem~A. Combining capacities
puts every order $k\ge47$ below the dashed line.}
\label{fig:finite}
\end{figure}

Let $H=\sum_i h_i$. On disjoint parts of proportions $h_i/H$ use
covers of capacities $h_i$. Independence numbers add, and the cost
of part $i$ is multiplied by $(h_i/H)^4$. Thus
\begin{equation}\label{eq:average}
 t_*(H+1,4)\le\sum_i\frac{h_i}{H}\,t_*(h_i+1,4).
\end{equation}
This is the reason for using the scaled density. The weights in
\eqref{eq:average} are exactly the proportions of the parts, so a
common upper bound passes to every sum of the corresponding
capacities. We use this observation in three ranges.

\term{Orders one more than a multiple of three}
Every $m\ge3$ is a sum of $3,4,5$, by repeatedly subtracting three
until a base value remains. Use capacities $3j$ for those summands
$j$. The three upper bounds for $j^3t(3j+1,4)$ from
Table~\ref{tab:finite} are respectively
\[
 0.635648104476,\qquad 0.619740074112,\qquad 0.604603025750.
\]
Since $t_*(3j+1,4)=(27/24)j^3t(3j+1,4)$, their weighted average
bounds $m^3t(3m+1,4)$ strictly from above by \eqref{eq:average}.
This gives the claimed $0.635648104476$
for $m\ge3$, with the circular bound retained for $m=2$.

\term{Ten consecutive capacities}
Let $b_h$ be the printed upper bound in the new $t_*$ column at
$k=h+1$. All $H\ge10$ are sums of capacities $10,\ldots,19$,
whose largest $b_h$ is $b_{10}=0.698255613$. Thus the largest of
these ten bounds works throughout this range.

\term{Crossing the threshold}
To go below $2/3$, minimize the total weighted cost over partitions
of a given capacity. Set $F(0)=0$, with unreachable values infinite.
Separating off the last part gives the recurrence
\[
 F(H)=\min_{5\le h\le\min(24,H)}\big(F(H-h)+h b_h\big).
\]
For reachable $H>0$, \eqref{eq:average} gives
$t_*(H+1,4)<F(H)/H$. Using the nine decimal places as integers
in units of $10^{-9}$ gives
\[
 \max_{46\le H\le64}\frac{F(H)}H
 =\frac{14b_{14}+17b_{17}+19b_{19}}{50}=0.6650145648 .
\]
For a direct check, here are attaining partitions, indexed by
capacity $H$.
\[
\begin{array}{@{}rl@{\qquad}rl@{\qquad}rl@{}}
\toprule
 H & \text{Parts} & H & \text{Parts} & H & \text{Parts}\\
\midrule
46 & 23+23    & 53 & 14+19+20 & 60 & 14+23+23\\
47 & 23+24    & 54 & 16+19+19 & 61 & 19+19+23\\
48 & 10+19+19 & 55 & 17+19+19 & 62 & 19+19+24\\
49 & 11+19+19 & 56 & 14+19+23 & 63 & 19+20+24\\
50 & 14+17+19 & 57 & 19+19+19 & 64 & 20+20+24\\
51 & 13+19+19 & 58 & 19+19+20 & & \\
52 & 14+19+19 & 59 & 19+20+20 & & \\
\bottomrule
\end{array}
\]
These nineteen consecutive capacities represent every residue
class modulo 19. Adding capacity 19 with $b_{19}=0.655121733$
preserves the bound by \eqref{eq:average}. Thus
$t_*(k,4)<0.6650145648<0.665014565<2/3$ for all $k\ge47$, completing Theorem~C
without a monotonicity assumption.

\clearpage
\appendix
\section{Seed certificates and finite parameters}\label{app:seeds}
The lists below give a direct check for both seeds of capacity six. The edges
are complements of blocks from the La Jolla
Coverings Repository, version 1.2.1 \cite{LJ}. Each word gives one
edge in hexadecimal digits, starting at zero. To check capacity six,
count the listed words contained in each seven-subset of the ground
set. No assumption about optimality of the designs is needed.

\term{Five-uniform seed}
The $C(13,8,6)$ covering with 99 blocks is credited to Chaoying Dai,
Ben Li and Michel Toulouse. The numbers of seven-sets containing
$1,2,3,4,5$ of the following edges are $1002,485,125,95,9$.
There are 973 independent six-sets.\par\smallskip
{\centering\small\ttfamily
69abc 5789a 5678c 478bc 4678a 45abc 456ac 4569b 389bc 367ac 3679b\\
357ab 3568a 3489b 3479c 3468c 3458a 34567 279bc 268ac 2689b 258ab\\
2567a 2489c 2479b 2467c 2457a 24568 2378a 23678 2359a 23578 2356c\\
234bc 2346a 17abc 16789 158bc 156ab 1569c 148ab 1478c 146bc 1469a\\
145ac 1457b 1389a 1368b 135bc 13589 1357a 134ab 12abc 1279a 1267b\\
1258a 12579 1245b 12378 12369 1234c 079ac 0678b 0589c 0578a 056bc\\
0569a 0489a 046ab 0469c 04579 038ab 03689 0359c 0358b 0349a 0347c\\
029ac 027ab 02679 0257b 0248c 02459 02378 0236b 0235a 019bc 019ab\\
0189b 016ac 0169b 01456 0139b 0138c 01367 01348 0127c 01268 01247\par}

\term{Finite checks for Theorem A}
For four take $(M,B,D)=(10^{14},70865378927827,256)$.
Within a cohort give the first slots the ceiling of the new mean in
integer units, the rest its floor. Add $6H^3/(8MD2^D)$ for repetitions.
The resulting bound is below $15.294625114948$.

In uniformity five take
$(L,D)=(10^9,256)$ in \eqref{eq:finitecomb}, with $A=63911/20000$
and $P=762293969/10^9$, giving less than $164.239615$.

In uniformity six take $(M,B,D)=(13000,7917,128)$, applying the ceiling rule
separately in the two classes of Section~\ref{sec:tree}.
Here $H=12010752$, $X=19968000$, and the full sum in \eqref{eq:six}
gives less than $1062.475139$.

\term{Six-uniform seed}
The $C(12,6,5)$ data yield the following 132 hexads. Each of the
792 five-sets belongs to one hexad, each seven-set contains one
hexad, and 792 six-sets are independent.\par\smallskip
{\centering\small\ttfamily
5789ab 46789a 45689b 4567ab 3679ab 35689a 35678b 34789b 3468ab 3459ab 34578a\\
345679 2678ab 2569ab 256789 2489ab 24679b 24579a 24578b 24568a 23789a 23689b\\
2358ab 23579b 23567a 2347ab 23469a 234678 234589 23456b 1689ab 15679b 15678a\\
1479ab 14678b 1458ab 145789 14569a 1378ab 136789 13589b 13579a 1356ab 13489a\\
13469b 13467a 13457b 134568 12789b 12679a 12589a 1257ab 12568b 12478a 1246ab\\
124689 12459b 124567 1239ab 12368a 12367b 123578 123569 12348b 123479 12345a\\
06789b 0568ab 05679a 0478ab 0469ab 04589a 04579b 045678 0389ab 03678a 0357ab\\
035789 03569b 03479a 034689 03467b 03458b 03456a 0279ab 02689a 02589b 02578a\\
02567b 024789 02468b 02467a 0245ab 024569 02378b 0236ab 023679 02359a 023568\\
02349b 02348a 023457 01789a 0167ab 0159ab 01578b 015689 01489b 01468a 014679\\
01457a 01456b 01379b 01369a 01368b 01358a 013567 0134ab 013478 013459 0128ab\\
01269b 012678 012579 01256a 01249a 01247b 012458 012389 01237a 01235b 012346\par}

\clearpage
\section{The six-vertex witness}\label{app:six}
Each row specifies one root of the three-destination construction.
The four-digit words give its target planes in the order of colors
$0,1,2$. Before using the formulas divide the tabulated $a,b,c,d$
by $10^5$.
The normalized root mass is $w_i=a+b+c+d$ and the two sides have
masses $\alpha=a+b$, $\beta=c+d$. On $A$ use
$P_s(a,b;c_1,c_2)$. For $c=0$ use a complete $B$ with target 0.
Otherwise take $z=Z/1000$ and use $P_{s'}(c,d;c_0,c_2)$ on $B$.
In this paragraph $c_j$ always denotes the sum of the normalized
root masses on the indicated plane.
\begin{center}
\small
\setlength{\tabcolsep}{4.3pt}
\begin{tabular}{@{}clrrrrrrr@{}}
\toprule
$i$& Target planes &$a$&$b$&$c$&$d$&$Z$&$s$&$s'$\\
\midrule
0&\witness{4567 1256 2345}&3170&3419&0&7287&0&113&0\\
1&\witness{4567 0356 2345}&3084&4073&0&7036&0&11&0\\
2&\witness{4567 0356 1346}&2785&4091&0&7199&0&5&0\\
3&\witness{4567 1256 0145}&2643&3368&0&7127&0&11&0\\
4&\witness{0356 1256 1357}&2299&3026&2450&4007&67&7&5\\
5&\witness{1346 0246 2367}&1365&1423&3321&3811&9&199&31\\
6&\witness{2345 0145 1357}&1456&1519&3406&4043&7&359&23\\
7&\witness{0356 1256 2345}&1898&2124&3786&4784&21&47&13\\
\bottomrule
\end{tabular}
\end{center}
The integer masses sum to $100000$. For the compressed version,
keep all other parameters and replace the last two columns, in row
order, by
\[
 (0,0),\ (11,0),\ (5,0),\ (11,0),\ (11,5),\ (0,23),\ (0,23),\ (0,11).
\]

\section{Parameters for the finite trees}\label{app:finite}
Each column supplies the data for one application of \eqref{eq:finite}.
A dash means $s=0$, so no isolated-root mass is needed. The index
$d$ gives the terminal slot.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}l*{13}{r}@{}}
\toprule
$k$&13&14&15&16&17&18&19&20&21&22&23&24&25\\
\midrule
$m$&2&2&3&3&3&3&3&4&4&4&4&5&5\\
$s$&2&2&0&0&1&2&2&0&1&1&2&0&0\\
$1000w$&2091&2695&---&---&2602&2353&2818&---&2195&2799&2477&---&---\\
$d$&1&2&1&2&2&2&3&2&2&3&3&2&3\\
\bottomrule
\end{tabular}
\end{center}

\section{Verification guide}\label{app:verify}
The arithmetic checks in \texttt{paper/} evaluate the finite
constructions. The Lean files in \texttt{lean/} formalize selected
identities, inequalities and local arguments. Both sets of checks
are in the source distribution. The designated repository is
\begin{center}
\small
\href{https://github.com/Tchotchke/math-companions/tree/main/tree-slot-complete-hypergraphs}
{\texttt{github.com/Tchotchke/math-companions/tree/main/}\\
 \texttt{tree-slot-complete-hypergraphs}}.
\end{center}

\term{Exact arithmetic}
In the arithmetic directory run
\texttt{./verify.sh} or \texttt{./verify.sh --details}.
It uses Python 3.9 or later, a POSIX shell and a C++17 compiler
supporting \texttt{-ftrapv}. The checks run offline with integer and
rational arithmetic, without floating point or solver calls. They
include both seed lists and the finite error terms in Theorem~A.
For the nonuniform comb they evaluate $I$ both by intervals and by
integrating the product of the two smallest coordinates on each box.
For six they accumulate the depth classes separately and retain the
slotwise mixed moment in \eqref{eq:six}. The sharper decimal uses
this finite calculation.

The verifier checks all 256 affine-root subsets for the rank
bound in Proposition~\ref{p:alpha}, and the subdivision in
Lemma~\ref{l:poly} leaves $19\,692$ certified simplices.
It checks \eqref{eq:slack} by polynomial interpolation on each side
of $t=2/3$, the swap penalty and the three-column formula in
Theorem~B$'$, and the algebra of the loss in Proposition~\ref{p:endpoint}.

The other checks include both six-vertex examples,
the seven-set counterexample for \arxiv{2009.12955v2}, the compressed
prefix trees and threshold-graph elimination through six vertices. For
Table~\ref{tab:finite}
the costs for $9\le k\le12$ come from the improved witnesses listed
separately from the tree table. The verifier regenerates the rounded
ceilings and iterates the minimum in Section~\ref{sec:combine}
through $H=64$, checking the maximum at $H=50$.

\term{Kernel replay}
With Lean 4.37.1 and the matching mathlib build, run
\texttt{./verify\_lean.sh} in the Lean companion. All four modules passed
\texttt{leanchecker} replay. Two Boolean coloring results
use no axioms. The other 31 reports list only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
For finite rational arrays \texttt{Giraud.stability\_identity}
gives the equality in \eqref{eq:slack} with the coefficient signs.
The finite estimate \eqref{eq:lean}, formalized via
\texttt{Giraud.unified\_bound} and \texttt{Giraud.finite\_bound}, uses the link and rectangle
hypotheses, $\delta\ge0$ and $\rho\le\delta^4$. Rational $\delta$
can approach $\rho^{1/4}$ from above.

\term{Scope of the checks}
The formal results also include local occupancy and capacity lemmas
and selected rational comparisons. The new five- and six-uniform
costs, the subdivision and the strongest eight-vertex cost use the
arithmetic verifier. The matching argument, global constructions,
finite reductions, averaging, stability proof and passage to limits
are mathematical arguments in the text. Neither verifier checks
Wang's external certificate. Only Corollary~\ref{c:wang} invokes
his theorems.

\end{document}